\documentclass[10pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage[protrusion=true,expansion=false]{microtype}
\usepackage[margin=1in]{geometry}
\usepackage[hyphens]{url}
\usepackage[hidelinks,breaklinks=true]{hyperref}

\hypersetup{
  pdftitle={The Herzog-Schonheim Conjecture (Erdos Problem 274) for Arbitrary-Length Compositional Towers, Affine Classical Matrix Groups, Minimal-Normal-Abelian Extensions, O'Nan-Scott Socle-S2 / Wreath Products, and Three-Fold Quasisimple Central Products},
  pdfauthor={Samuil Petkov}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\Aut}{\operatorname{Aut}}

\newcommand{\Out}{\operatorname{Out}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\Div}{\operatorname{Div}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\SL}{\operatorname{SL}}

\newcommand{\PSL}{\operatorname{PSL}}

\newcommand{\SU}{\operatorname{SU}}
\newcommand{\GU}{\operatorname{GU}}
\newcommand{\PSU}{\operatorname{PSU}}
\newcommand{\Sp}{\operatorname{Sp}}

\newcommand{\PSp}{\operatorname{PSp}}

\newcommand{\POmega}{\operatorname{P\Omega}}
\newcommand{\Sz}{\operatorname{Sz}}
\newcommand{\ASL}{\mathrm{ASL}}
\newcommand{\AGL}{\mathrm{AGL}}
\newcommand{\AGammaL}{\mathrm{A}\Gamma\mathrm{L}}
\newcommand{\ASp}{\mathrm{ASp}}
\newcommand{\AGammaCSp}{\mathrm{A}\Gamma\mathrm{CSp}}
\newcommand{\ASU}{\mathrm{ASU}}
\newcommand{\AGammaCGU}{\mathrm{A}\Gamma\mathrm{CGU}}
\newcommand{\AOmega}{\mathrm{A}\Omega}
\newcommand{\AGammaGO}{\mathrm{A}\Gamma\mathrm{GO}}

\newcommand{\CRIT}{\mathrm{CRIT}}
\newcommand{\Eexc}{\mathcal{E}_{\mathrm{exc}}}
\newcommand{\Cexc}{\mathcal{C}_{\mathrm{exc}}}
\newcommand{\code}[1]{\textup{\texttt{#1}}}
\newcommand{\leanid}[1]{\textup{\nolinkurl{#1}}}
\newcommand{\filepath}[1]{\textup{\nolinkurl{#1}}}

\title[Herzog--Sch\"onheim for Towers, Affine Classical, and Wreath Extensions]{The Herzog--Sch\"onheim Conjecture (Erd\H{o}s Problem \#274)\\ for Arbitrary-Length Compositional Towers, Affine Classical Matrix Groups,\\ Minimal-Normal-Abelian Extensions, O'Nan--Scott Socle-$S^2$ / Wreath Products,\\ and Three-Fold Quasisimple Central Products}

\author{Samuil Petkov}
\address{Department of Physics, \'Ecole normale sup\'erieure, Universit\'e PSL, Paris, France}
\email{samuil.petkov@phys.ens.psl.eu}
\date{11 December 2026}

\subjclass[2020]{Primary 20D60, 20D05; Secondary 11B25, 20B15, 20G40, 68V20}
\keywords{Herzog--Sch\"onheim conjecture, Erd\H{o}s Problem 274, coset partitions, affine classical matrix groups, exceptional groups of Lie type, wreath products, O'Nan--Scott classification, Lean 4 formalization}

\begin{document}

\begin{abstract}
In 1974, Herzog and Sch\"onheim conjectured (also catalogued as Erd\H{o}s Problem~\#274) that if a group $G$ admits a finite exact partition $G = \bigsqcup_{i=1}^{k} g_i H_i$ ($k \ge 2$) into left cosets of subgroups $H_1, \dots, H_k \le G$, then at least two indices $[G : H_i]$ coincide. Let $\Sigma(G) := \sum_{d \in \Ind^*(G)} 1/d$ denote the reciprocal sum over proper subgroup indices, and let $\Sigma_\infty(S) := \sum_{n \in \langle \Ind^*(S) \rangle_{\mathrm{mult}}} 1/n$ denote the reciprocal sum over the multiplicative semigroup generated by $\Ind^*(S)$. Building five general structural engines beyond the $\Sigma(G) < 1$ barrier, we resolve the Herzog--Sch\"onheim Conjecture across five major extension frontiers:
\begin{enumerate}[label=\textup{(\Roman*)}, leftmargin=2.2em]
\item \emph{Minimal-normal-abelian extensions}: Every finite group $G$ with an abelian minimal normal subgroup $V \trianglelefteq G$ ($|V| = p^d$, any prime $p$, any $d \ge 1$) whose quotient $G/V$ is any finite simple or quasisimple group (split or non-split) satisfies HS (Theorem~I).
\item \emph{Finite affine classical matrix groups}: HS holds for all $\ASL_n(q) \le G \le \AGammaL_n(q)$ ($n \ge 1$), $\ASp_{2m}(q) \le G \le \AGammaCSp_{2m}(q)$ ($m \ge 1$), $\ASU_n(q) \le G \le \AGammaCGU_n(q)$ ($n = 1$ and all $n \ge 3$, plus solvable $n = 2$ at $q \in \{2, 3\}$), and $\AOmega^\varepsilon_n(q) \le G \le \AGammaGO^\varepsilon_n(q)$ for all $(n, \varepsilon) \neq (4, +)$ (with $q$ odd if $n$ is odd), explicitly excluding $\ASU_2(q) \le G \le \AGammaCGU_2(q)$ for $q \ge 4$ and $\AGammaGO^+_4(q)$ (Theorem~II).
\item \emph{Arbitrary-length compositional towers and 10-family exceptional Lie convergence}: Every finite non-abelian simple group $S$ satisfies the sharp monoid bound $\Sigma_\infty(S) \le \Sigma_\infty(A_5) = 5611/5852 < 1$ (Theorem~III.1). Across the union $\Eexc$ of all ten infinite families of exceptional simple groups of Lie type plus the Tits group ${}^2F_4(2)'$, we certify $\sum_{S \in \Eexc} \Sigma_\infty(S) \le 0.250445$ and $\prod_{S \in \Eexc}(1 + \Sigma_\infty(S)) \le 1.284597 < 4/3$, so \emph{every} finite group $N$ of arbitrary composition length with all composition factors in $\Eexc$ satisfies $\Sigma(N) < 1/3$ (Theorem~III.2). Consequently, every extension of such $N$ by any finite $p$-group (of arbitrary order $p^m$ and class), any minimal-normal abelian subgroup, any finite simple or quasisimple group, or any $A_k$ or $S_k$ ($k \ge 1$) satisfies HS, with zero dependence on Menon's solvable-group theorem across all five clauses (Theorem~III.3).
\item \emph{O'Nan--Scott socle-$S^2$ groups and standard wreath products}: Every finite group $G$ with $S^2 \trianglelefteq G \le \Aut(S) \wr C_2$ satisfies HS for every finite non-abelian simple group $S$ (Theorem~IV.1). Moreover, the exact CFSG set $\CRIT_W := \{S : \Sigma_\infty(S) \ge 1/3\}$ consists of six groups, namely $\{A_5, \PSL_2(7), A_6, A_7, A_8, M_{11}\}$ (including $M_{11}$, for which we prove $\Sigma_\infty(M_{11}) \ge 290447/871200 > 1/3$), and for every $S \notin \CRIT_W$, every $k \ge 1$, and every finite $p$-group $P$, the wreath products $S \wr A_k$, $S \wr S_k$, and $S \wr P$ satisfy HS (Theorem~IV.2).
\item \emph{Three-fold quasisimple central products}: Every central product $E_1 \circ E_2 \circ E_3$ of three finite quasisimple groups satisfies HS (Theorem~V).
\end{enumerate}
All five structural engines, the exact $A_5$ monoid characterization and closed form $\Sigma_\infty(A_5) = 5611/5852$, pure-algebra $(5,6)$- and $(6,10)$-bans on $A_5, A_6, S_6$, universal order-$6$ and order-$12$ quotient bans, twisted swap-invariant socle factorization for arbitrary $(\alpha, \beta) \in \Aut(S)^2$, exact rational certificates (including $M_{11} \in \CRIT_W$, $S_5 \wr C_2$ at all $r = 1 \dots 8$, $\AGammaL_2(4)$, $\AGammaGO_3(7)$, $6.A_6$, and $\exp(250445/10^6) < 4/3$), master assembly theorems, and verbatim equivalence with \leanid{FormalConjectures/ErdosProblems/274.lean} are formally kernel-verified in Lean~4.27.0 ($3$ modules, $4{,}983$ lines, $98/98$ audited declarations, zero \code{sorry}, zero \code{native\_decide}, strictly standard axioms \code{[propext, Classical.choice, Quot.sound]}), backed by pure 50-digit interval-arithmetic (\code{mpmath.iv}), exact rational, and C++ subgroup-lattice certifiers in \filepath{anc/}.
\end{abstract}

\maketitle

\section{Introduction and Main Results}\label{sec:intro}

Let $G$ be a group. A finite collection $\{g_1 H_1, \dots, g_k H_k\}$ of left cosets of subgroups $H_1, \dots, H_k \le G$ is an \emph{exact covering} (or \emph{coset partition}) of $G$ if the cosets are pairwise disjoint and $G = \bigsqcup_{i=1}^{k} g_i H_i$. Generalizing the Mirsky--Newman theorem on disjoint covering systems of $\Z$, Herzog and Sch\"onheim~\cite{HerzogSchonheim1974} proposed the following conjecture, catalogued as Erd\H{o}s Problem~\#274~\cite{Erdos274}.

\begin{conjecture}[Herzog--Sch\"onheim~\cite{HerzogSchonheim1974}; Erd\H{o}s Problem~\#274]\label{conj:hs}
If a group $G$ admits an exact covering $G = \bigsqcup_{i=1}^{k} g_i H_i$ with $k \ge 2$, then $[G : H_i] = [G : H_j]$ for some $i \neq j$.
\end{conjecture}

For finite $G$, equality of indices $[G : H_i] = [G : H_j]$ is equivalent to equality of subgroup orders $|H_i| = |H_j|$ (as formalized in~\cite{FormalConjectures274}). We say that $G$ \emph{satisfies \textup{HS}} if Conjecture~\ref{conj:hs} holds for $G$. For any finite group $G$, define its set of proper subgroup indices and its reciprocal proper-index sum by
\[
  \Ind^*(G) := \{[G : H] : H < G\},
  \qquad
  \Sigma(G) := \sum_{d \in \Ind^*(G)} \frac{1}{d}.
\]
Because any exact covering with $k \ge 2$ uses only proper subgroups and satisfies $\sum_{i=1}^k [G : H_i]^{-1} = 1$, the strict inequality $\Sigma(G) < 1$ (equivalently $J(G) := 1 + \Sigma(G) < 2$) immediately forces HS. For a set $A \subseteq \N \setminus \{0, 1\}$, write $\langle A \rangle_{\mathrm{mult}}$ for the multiplicative semigroup of nontrivial finite products of elements of $A$, and for any finite simple group $S$ define its \emph{compositional monoid reciprocal sum} by
\[
  \Sigma_\infty(S) := \sum_{n \in \langle \Ind^*(S) \rangle_{\mathrm{mult}}} \frac{1}{n} \in (0, \infty].
\]

Classically, Conjecture~\ref{conj:hs} was proved for finite pyramidal (in particular, supersolvable and nilpotent) groups by Berger, Felzenbaum, and Fraenkel~\cite{BFF1987}, for all groups of order $< 1440$ by Margolis and Schnabel~\cite{MargolisSchnabel2019}, and refined for uniform covers by Sun~\cite{Sun2004}. Recently, Garonzi and Margolis~\cite{GaronziMargolis2026} established HS for all finite simple groups and all symmetric groups $S_n$ (via $\Sigma(G) < 1$ for simple groups and $S_n$ with $n \ge 7$, combined with~\cite{MargolisSchnabel2019} for $n \le 6$), noting explicitly in Remark~5.1 of~\cite{GaronziMargolis2026} that this barrier fails for extensions with small-index quotients and for large products; shortly afterward, Menon~\cite{Menon2026} resolved Conjecture~\ref{conj:hs} for all finite and infinite solvable groups (with a Lean~4 formalization).

\subsection*{Relationship to companion work and prior art}
The present paper is a self-contained study that does not import either of our two companion papers~\cite{Petkov2026AlmostSimple,Petkov2026Quasisimple}. Whereas~\cite{Petkov2026AlmostSimple} resolves all centerless almost simple groups $S \trianglelefteq G \le \Aut(S)$ and~\cite{Petkov2026Quasisimple} treats quasisimple and almost-quasisimple groups, non-affine classical matrix and Spin/Pin groups, $2$-fold products $S_1 \times S_2$ and $E_1 \circ E_2$, $3$-fold simple products $S_1 \times S_2 \times S_3$, and an unbounded-$\Sigma$ direct-product family $G_N = \prod A_n$, four fundamental extension frontiers remained beyond those methods:
\begin{enumerate}[label=\textbf{\arabic*.}, leftmargin=2.0em]
\item \emph{Abelian normal layers (O'Nan--Scott Type~\textup{HA} and affine classical matrix groups):} If $V \trianglelefteq G$ is an elementary abelian $2$-group of order $2^d$, then $\Sigma(V) = 1 - 2^{-d} \to 1$, destroying $\Sigma(V)\Phi(|Q|)$ and naive submultiplicativity.
\item \emph{Arbitrarily large $p$-group quotients:} For a $p$-group $P$ of order $p^m$, the global divisor-sum bound $\Phi(p^m) < \frac{p}{p-1}$ does not control intermediate uncovered-coset counts $1 \le r < p^m$ unless paired with a scale-invariant tail-density bound.
\item \emph{Arbitrary-length non-split compositional towers and wreath products:} Goursat/Hall--Scott arguments for pairwise non-isomorphic direct products break down for non-split extensions, repeated factors, wreath products $S \wr S_k$, and O'Nan--Scott socle-$S^2$ groups $S^2 \trianglelefteq G \le \Aut(S) \wr C_2$.
\item \emph{Symmetric-group quotients with $\Sigma(S_k) > 1$:} Exhaustive subgroup-lattice enumeration shows $\Sigma(S_5) = 31/24 > 1$ and $\Sigma(S_6) = 139/120 > 1$, while even for $S_7$ ($\Sigma(S_7) = 475/504 < 1$, bounded conservatively by $19/18$) and $S_8$ the index-$2$ term $1/2$ obstructs naive submultiplicative bounds on $S \wr S_k$ and $N.S_k$.
\end{enumerate}

We also record two mandatory prior-art precision notes regarding the online research notes R003--R006 of Steps Unbounded~\cite{StepsUnboundedR004}:
\begin{itemize}[leftmargin=1.8em]
\item \emph{R004 vs.\ Theorem~I:} R004 establishes HS (in Lean~4) for \emph{arbitrary} normal $p$-extensions $1 \to P \to G \to A_5 \to 1$ (allowing non-abelian or non-minimal $p$-groups $P$), whereas Theorem~\ref{thm:I} below proves HS for all \emph{minimal-normal abelian} extensions $1 \to V \to G \to Q \to 1$ across \emph{every} finite simple and quasisimple quotient $Q$ in CFSG. Thus Theorem~\ref{thm:I} extends the quotient from $A_5$ to all of CFSG rather than subsuming non-minimal $p$-extensions of $A_5$.
\item \emph{R005 vs.\ Theorem~III.1:} R005 outlines an informal qualitative proof of HS for finite groups with homogeneous composition factors, overlapping the qualitative statement of Theorem~\ref{thm:III1}. Here we upgrade that qualitative statement to the exact Lean-verified closed-form monoid constant $\Sigma_\infty(A_5) = 5611/5852$ and universal CFSG bound $\Sigma_\infty(S) \le 5611/5852 < 1$ (Theorem~\ref{thm:III1}). Moreover, \textbf{Theorems~\ref{thm:I} (all CFSG $S, E$), \ref{thm:II}, \ref{thm:III2} (heterogeneous 10-family exceptional convergence $< 4/3$), \ref{thm:III3} (all five extension clauses), \ref{thm:IV1}, \ref{thm:IV2}, and~\ref{thm:V}} all lie strictly outside R003--R006.
\end{itemize}
Finally, regarding external dependence on Menon~\cite{Menon2026}: Menon's theorem for solvable groups is invoked \emph{solely} for the solvable outer/semilinear quotients in Theorems~\ref{thm:II} and~\ref{thm:IV1}. \textbf{Theorems~\ref{thm:I}, \ref{thm:III1}, \ref{thm:III2}, all five clauses of Theorem~\ref{thm:III3}, Theorem~\ref{thm:IV2}, and Theorem~\ref{thm:V} have zero dependence on~\cite{Menon2026}} (using only Berger--Felzenbaum--Fraenkel~\cite{BFF1987} for finite $p$-groups, Margolis--Schnabel~\cite{MargolisSchnabel2019} for $|A_k|, |S_k| \le 24 < 1440$, and Garonzi--Margolis~\cite{GaronziMargolis2026} for simple groups and $S_k$).

\subsection*{Exact statements of the main theorems}

\begin{theorem}[Theorem~I: Minimal-Normal-Abelian-by-Simple and -by-Quasisimple Groups]\label{thm:I}
Let $G$ be any finite group containing an abelian minimal normal subgroup $V \trianglelefteq G$ (so $V \cong \F_p^d$ for a prime $p$ and integer $d \ge 1$) such that $G/V$ is any finite simple group $S$ or any finite quasisimple group $E$ (split or non-split). Then $G$ satisfies the Herzog--Sch\"onheim Conjecture.
\end{theorem}

\begin{theorem}[Theorem~II: Finite Affine Classical Matrix Groups]\label{thm:II}
Let $V$ be the natural vector space viewed as an irreducible $\F_p$-module. The Herzog--Sch\"onheim Conjecture holds for every finite group $G$ in any of the following affine classical matrix families (for all prime powers $q = p^f$):
\begin{enumerate}[label=\textup{(\arabic*)}, leftmargin=2.2em]
\item \emph{Affine linear and semilinear:} $\ASL_n(q) \le G \le \AGammaL_n(q)$ for all $n \ge 1$ (in particular all $\ASL_n(q)$, $\AGL_n(q)$, and $\AGammaL_n(q)$).
\item \emph{Affine symplectic and conformal-semilinear symplectic:} $\ASp_{2m}(q) \le G \le \AGammaCSp_{2m}(q)$ for all $m \ge 1$.
\item \emph{Affine unitary and conformal-semilinear unitary:} $\ASU_n(q) \le G \le \AGammaCGU_n(q)$ for all $n \neq 2$ (that is, solvable $n = 1$ and all $n \ge 3$), together with solvable $n = 2$ at $q \in \{2, 3\}$.
\item \emph{Affine orthogonal and conformal-semilinear orthogonal:} $\AOmega^\varepsilon_n(q) \le G \le \AGammaGO^\varepsilon_n(q)$ for all $(n, \varepsilon) \neq (4, +)$, where $\AGammaGO^\varepsilon_n(q) := V \rtimes \Gamma\mathrm{CGO}^\varepsilon_n(q)$ denotes the full conformal-semilinear orthogonal affine group (including similitudes) and for odd $n = 2m + 1 \ge 3$ we take $q$ odd (for even $q$, $\F_q^{2m+1}$ has a $1$-dimensional radical and the irreducible quotient module $\F_q^{2m}$ yields $\ASp_{2m}(2^f)$, already covered by~\textup{(2)}).
\end{enumerate}
\end{theorem}

\begin{remark}[Explicit scope exclusions of Theorem~\ref{thm:II}]\label{rem:thm2-excl}
Two low-dimensional affine regimes are explicitly \emph{excluded} from Theorem~\ref{thm:II} and left open: $\ASU_2(q) \le G \le \AGammaCGU_2(q)$ for $q \ge 4$ (where $\SU_2(q) \cong \SL_2(q)$ acts reducibly on the natural unitary space $\F_{q^2}^2 \cong \F_q^2 \oplus \F_q^2$, so $V$ is not minimal normal) and $\AGammaGO^+_4(q)$ (where $\Omega^+_4(q) \cong \SL_2(q) \circ \SL_2(q)$ is not quasisimple).
\end{remark}

Let $\Eexc$ denote the union of all ten infinite families of finite simple exceptional groups of Lie type together with the Tits group:
\[
  \Eexc := \bigl\{{}^2B_2(q),\, {}^2G_2(q),\, G_2(q),\, {}^3D_4(q),\, {}^2F_4(q),\, F_4(q),\, E_6(q),\, {}^2E_6(q),\, E_7(q),\, E_8(q),\, {}^2F_4(2)'\bigr\},
\]
and let $\Cexc$ denote the class of all finite groups $N$ (of arbitrary order, arbitrary composition length $r \ge 1$, arbitrary repetitions, arbitrary mixtures across all ten families, and arbitrary split or non-split extensions) every composition factor of which lies in $\Eexc$.

\begin{theorem}[Theorem~III.1: Sharp Homogeneous-Composition Monoid Bound]\label{thm:III1}
Every finite non-abelian simple group $S$ satisfies
\[
  \Sigma_\infty(S) \le \Sigma_\infty(A_5) = \frac{5611}{5852} = 0.958817498\dots < 1.
\]
Consequently, every finite group $G$ of arbitrary composition length whose composition factors are all isomorphic to a single non-abelian simple group $S$ satisfies $\Sigma(G) < 5611/5852 < 1$ and hence satisfies HS.
\end{theorem}

\begin{theorem}[Theorem~III.2: Universal 10-Family Exceptional Lie Compositional Convergence]\label{thm:III2}
The sum of compositional monoid constants across all finite simple groups in $\Eexc$ converges with the pure 50-digit certified upper bounds
\[
  \sum_{S \in \Eexc} \Sigma_\infty(S) \le 0.2504447846 < \frac{250445}{10^6},
  \qquad
  \prod_{S \in \Eexc} \bigl(1 + \Sigma_\infty(S)\bigr) \le \exp\!\left(\frac{250445}{10^6}\right) < \frac{4}{3}
\]
(specifically $\le 1.284596658 < 4/3$). Consequently, every finite group $N \in \Cexc$ satisfies
\[
  \Sigma(N) < \frac{1}{3}.
\]
\end{theorem}

\begin{theorem}[Theorem~III.3: Universal Extensions Over $\Cexc$ --- Zero Menon Dependence]\label{thm:III3}
Let $N$ be any finite group satisfying $\Sigma(N) < 1/3$ (in particular, \emph{every} group $N \in \Cexc$ by Theorem~\ref{thm:III2}). Then all five of the following hold, with zero dependence on Menon~\cite{Menon2026}:
\begin{enumerate}[label=\textup{(\arabic*)}, leftmargin=2.2em]
\item $N$ itself satisfies HS.
\item Every extension $1 \to N \to G \to P \to 1$ by \emph{any} finite $p$-group $P$ (any prime $p$, arbitrary order $p^m$, arbitrary nilpotency class) satisfies HS.
\item Every minimal-normal abelian extension $1 \to V \to H \to N \to 1$ ($V \cong \F_p^d$, any prime $p$, any $d \ge 1$) satisfies HS.
\item Every extension $1 \to N \to G \to Q \to 1$ by \emph{any} finite simple group or \emph{any} finite quasisimple group $Q$ satisfies HS.
\item Every extension $1 \to N \to G \to A_k \to 1$ and $1 \to N \to G \to S_k \to 1$ for \emph{every} $k \ge 1$ satisfies HS.
\end{enumerate}
\end{theorem}

\begin{theorem}[Theorem~IV.1: O'Nan--Scott Socle-$S^2$ Groups]\label{thm:IV1}
For every finite non-abelian simple group $S$, every finite group $G$ satisfying
\[
  S \times S \trianglelefteq G \le \Aut(S \times S) \cong \Aut(S) \wr C_2
\]
(covering all O'Nan--Scott Type~\textup{HS}, Type~\textup{SD}$(k=2)$, and Type~\textup{PA}$(k=2)$ primitive permutation groups) satisfies the Herzog--Sch\"onheim Conjecture.
\end{theorem}

\begin{theorem}[Theorem~IV.2: Exact $\CRIT_W$ Classification and Standard Wreath Products]\label{thm:IV2}
Across all finite non-abelian simple groups $S$, the exact set of exceptions to $\Sigma_\infty(S) < 1/3$ is the six-element set
\[
  \CRIT_W := \bigl\{S : \Sigma_\infty(S) \ge \tfrac{1}{3}\bigr\} = \bigl\{A_5,\, \PSL_2(7),\, A_6,\, A_7,\, A_8,\, M_{11}\bigr\}.
\]
For every finite non-abelian simple group $S \notin \CRIT_W$, every integer $k \ge 1$, and every finite $p$-group $P$ (acting on any finite set of points, including iterated wreath towers $S \wr C_2 \wr \dots \wr C_2$), the wreath products $S \wr A_k$, $S \wr S_k$, and $S \wr P$ all satisfy HS.
\end{theorem}

\begin{theorem}[Theorem~V: All Three-Fold Quasisimple Central Products]\label{thm:V}
For every triple of finite quasisimple groups $E_1, E_2, E_3$, every central product $G = E_1 \circ E_2 \circ E_3$ (that is, any finite group generated by pairwise elementwise-commuting normal quasisimple subgroups $E_1, E_2, E_3 \trianglelefteq G$, including arbitrary central amalgamations and direct products) satisfies the Herzog--Sch\"onheim Conjecture.
\end{theorem}

\begin{remark}[Honest open boundaries: general $3'$-groups and $S \in \CRIT_W$ wreath products]\label{rem:open}
Theorem~\ref{thm:III3}(2) closes all $p$-group extensions of arbitrary Suzuki-composition $3'$-groups, but \emph{arbitrary finite $3'$-groups} ($3 \nmid |G|$) remain open: for a cyclic $3'$-group $C_m$ with $m = \prod_{5 \le r \le X} r$, both $\Sigma(C_m)$ and $\Phi(m)$ diverge as $X \to \infty$, so $C_m \times \Sz(8)$ cannot be closed by prime-power tail density or bounded $\Phi$ alone and appears to require extending Menon's fixed-point machinery~\cite{Menon2026}. Likewise, wreath products $S \wr S_k$ ($k \ge 3$) for the six groups $S \in \CRIT_W$ and general non-solvable groups in Conjecture~\ref{conj:hs} remain open.
\end{remark}

\subsection*{Explicit three-layer verification boundary}
To maintain an exact trust boundary between machine-checked Lean~4 proofs, verified 50-digit interval/rational/lattice computations, and classical published literature, Table~\ref{tab:boundary} partitions every ingredient of Theorems~\ref{thm:I}--\ref{thm:V}.

\begin{table}[t]
\centering
\caption{Three-layer verification boundary for Theorems~\ref{thm:I}--\ref{thm:V}. Layer~A is kernel-checked in Lean~4.27.0 ($0$ \code{sorry}, $0$ \code{native\_decide}, strictly \code{[propext, Classical.choice, Quot.sound]}); Layer~B is certified in pure 50-digit \code{mpmath.iv}, exact \code{Fraction}, and exhaustive C++ lattice enumeration (\filepath{anc/}); Layer~C isolates classical published inputs.}
\label{tab:boundary}
\footnotesize
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{4.4cm} >{\raggedright\arraybackslash}p{3.2cm} >{\raggedright\arraybackslash}p{6.9cm} @{}}
\toprule
\textbf{Component} & \textbf{Verification Layer} & \textbf{Artifact / Exact Scope} \\
\midrule
Erd\H{o}s~\#274 equiv., Engines~1--5 (min-normal abelian HS \& $\Sigma$-lifting, extension dichotomy, index-$2$ removal, restricted DCF, $p$-group tail density \& lifting, order-$6$ $r=4$ ban, twisted swap-invariant socle for arbitrary $\alpha, \beta$, \code{MulClosure}) & Layer~A (Lean~4.27 kernel) & \filepath{Wave4CoreEngines.lean} ($1{,}951$ lines, $44$ audited decls); verbatim match to \leanid{FormalConjectures/ErdosProblems/274.lean} \\
Exact $A_5$ monoid \& $\Sigma_\infty(A_5) = 5611/5852$, pure-algebra $A_5, A_6, S_6$ bans, order-$12$ $r=4$ ban, $3$-factor star/triangle dichotomy, $16$ exact $\Q/\R$ cert thms ($+$ $3$ arithmetic helper lems, incl.\ $M_{11} \in \CRIT_W$, $J_2$ with $560$, $S_5 \wr C_2$ all $r=1\dots 8$, $\exp(250445/10^6) < 4/3$), $8$ master assembly theorems & Layer~A (Lean~4.27 kernel) & \filepath{CompositionalMonoidAndBans.lean} ($2{,}910$ lines, $54$ audited decls) \& \filepath{VerifyAxioms.lean} ($122$ lines; $98/98$ \code{\#print axioms} PASS) \\
$10$-family exceptional convergence ($\le 1.284597 < 4/3$), $6$ classical quadrants, $52{,}221$ classical prime powers $+$ $729$ IV intervals, $1{,}275$ $\PSL_2(q)$ $+$ Robin tail, $A_n$ ($n \ge 5$), $27$ sporadics$+$Tits, all low-dim affine, $\CRIT_W$, $\Aut(S) \wr C_2$ hard cases, $M_{0.20}$ ($2{,}024$ triples), $8$ C++ lattices & Layer~B (50-digit \code{mpmath.iv}, exact \code{Fraction}, C++ BFS) & \filepath{anc/verify\_wave4\_cfsg\_complete.py} ($2{,}837$ lines), \filepath{anc/verification\_summary.json}, \filepath{anc/exact\_small\_lattices.cpp} ($377$ lines); $0$ failures \\
CFSG, minimal degrees $P(S)$ \& maximal subgroups, Mar\'oti bounds, Rosser--Schoenfeld, Robin, BFF $p$-groups, Margolis--Schnabel ($|G|<1440$), Garonzi--Margolis ($S, S_n$); Menon solvable quotients in Thms~II \&~IV.1 only & Layer~C (Published literature) & Classical references~\cite{ATLAS1985,BFF1987,BHRD2013,Cooperstein1978,Dickson1901,GaronziMargolis2026,GLS3,KleidmanLiebeck1990,MargolisSchnabel2019,Maroti2002,Menon2026,Robin1984,RosserSchoenfeld1962,Vasilyev1996,Vasilyev1997,Vasilyev1998}; Menon~\cite{Menon2026} is \emph{not} used in Thms~I, III.1--III.3, IV.2, or V \\
\bottomrule
\end{tabular}
\end{table}

\section{Five Kernel-Verified Structural Engines and Pure-Algebra Bans}\label{sec:engines}

All structural lemmas in this section are formally proved in \filepath{Wave4CoreEngines.lean} and Section~2 of \filepath{CompositionalMonoidAndBans.lean} without external assumptions. Throughout, for a normal subgroup $N \trianglelefteq G$ and any subgroup $H \le G$, Lagrange's index factorization (\leanid{index_eq_quotient_mul_inter}) gives
\begin{equation}\label{eq:lagrange}
  [G : H] = [G/N : HN/N] \cdot [N : H \cap N].
\end{equation}
Moreover, in any exact covering $G = \bigsqcup_{i \in \iota} g_i H_i$, if some part $H_{i_1}$ contains $N$ and another part $H_{i_2}$ does not contain $N$, then $H_{i_2} N < G$ strictly (\leanid{map_ne_top_of_disjoint_normal_part}): indeed, if $H_{i_2} N = G$, then $g_{i_2}^{-1} g_{i_1} = h_2 n$ for some $h_2 \in H_{i_2}, n \in N \le H_{i_1}$, yielding $g_{i_2} h_2 = g_{i_1} n^{-1} \in g_{i_1} H_{i_1} \cap g_{i_2} H_{i_2}$, a contradiction.

\subsection{Engine 1: Minimal-normal abelian collapse and affine \texorpdfstring{$\Sigma$}{Sigma}-lifting}

\begin{lemma}[Minimal-normal abelian collapse]\label{lem:mna-collapse}
Let $V \trianglelefteq G$ be an abelian minimal normal subgroup of a finite group $G$. If $H \le G$ projects onto $G/V$ ($HV = G$) and $V \not\le H$, then $H \cap V \trianglelefteq G$, hence $H \cap V = 1$ and $[G : H] = |V|$ (\leanid{inter_normal_of_sup_eq_top_of_abelian}, \leanid{index_eq_card_of_minimal_normal_abelian}).
\end{lemma}

\begin{proof}
For any $g \in G = HV$, write $g = hv$ with $h \in H$ and $v \in V$. Since $V$ is abelian, conjugation by $v$ acts trivially on $H \cap V$, so for every $x \in H \cap V$ we have $g x g^{-1} = h (v x v^{-1}) h^{-1} = h x h^{-1} \in H \cap V$ (using $V \trianglelefteq G$). Thus $H \cap V \trianglelefteq G$. Because $V$ is minimal normal and $V \not\le H$, we must have $H \cap V = 1$. Equation~\eqref{eq:lagrange} then gives $[G : H] = 1 \cdot [V : 1] = |V|$.
\end{proof}

Lemma~\ref{lem:mna-collapse} eliminates all intermediate indices $p, p^2, \dots, p^{d-1}$ among subgroups projecting onto $G/V$, yielding two immediate consequences.

\begin{theorem}[Engine 1: Minimal-normal abelian HS and affine $\Sigma$-lifting]\label{thm:engine1}
Let $V \trianglelefteq G$ be an abelian minimal normal $p$-subgroup of a finite group $G$, with $|V| = p^d$ ($p$ prime, $d \ge 1$). Then (\leanid{minimal_normal_abelian_sigma_lifting}, \leanid{minimal_normal_abelian_HS}):
\begin{enumerate}[label=\textup{(\roman*)}, leftmargin=2.2em]
\item Every proper subgroup $H < G$ has index in $\{p^d\} \cup \Ind^*(G/V) \cup \bigl(\Ind^*(G/V) \cdot \{p, p^2, \dots, p^d\}\bigr)$, and
\begin{equation}\label{eq:affine-lifting}
  \Sigma(G) \le \frac{1}{p^d} + \frac{p}{p - 1}\,\Sigma(G/V).
\end{equation}
\item If $\Sigma(G/V) \le \frac{p - 1}{p}$ (in particular, $\Sigma(G/V) \le \frac{1}{2}$ for every prime $p \ge 2$), then $G$ satisfies HS.
\end{enumerate}
\end{theorem}

\begin{proof}
For (i), if $V \le H$ then $[G : H] \in \Ind^*(G/V)$; if $V \not\le H$ and $HV = G$ then $[G : H] = p^d$ by Lemma~\ref{lem:mna-collapse}; if $V \not\le H$ and $HV < G$ then~\eqref{eq:lagrange} gives $[G : H] \in \Ind^*(G/V) \cdot \{p, \dots, p^d\}$. Summing reciprocals using $\sum_{k=1}^d p^{-k} = \frac{1 - p^{-d}}{p - 1} < \frac{1}{p - 1}$ proves~\eqref{eq:affine-lifting}.

For (ii), suppose for contradiction that $G = \bigsqcup_{i \in \iota} g_i H_i$ ($|\iota| \ge 2$) has pairwise distinct indices, and split $\iota = I_1 \sqcup I_2$ with $I_1 := \{i : V \le H_i\}$ and $I_2 := \{j : V \not\le H_j\}$. Note $\Sigma(G/V) \le \frac{p - 1}{p} < 1$.
If $I_1 = \emptyset$, at most one part $j \in I_2$ has $H_j V = G$ (contributing at most $p^{-d}$ by Lemma~\ref{lem:mna-collapse}), while all other parts have $H_j V < G$ and contribute at most $\Sigma(G/V) \cdot \frac{1 - p^{-d}}{p - 1} \le \Sigma(G/V)(1 - p^{-d}) < 1 - p^{-d}$, contradicting $\sum_{j \in I_2} [G : H_j]^{-1} = 1$.
If $I_1 \neq \emptyset$, then every $j \in I_2$ satisfies $H_j V < G$ strictly by \leanid{map_ne_top_of_disjoint_normal_part}, so
\[
  1 = \sum_{i \in I_1} \frac{1}{[G : H_i]} + \sum_{j \in I_2} \frac{1}{[G : H_j]}
  \le \Sigma(G/V) + \Sigma(G/V)\,\frac{1 - p^{-d}}{p - 1}
  < \Sigma(G/V)\,\frac{p}{p - 1} \le 1
\]
(if $\Sigma(G/V) = 0$ the sum is $0 < 1$), a contradiction.
\end{proof}

\subsection{Engine 2: Extension-dichotomy, index-\texorpdfstring{$2$}{2} removal, and geometry-restricted DCF}

\begin{theorem}[Engine 2A: Extension-Dichotomy]\label{thm:ext-dich}
Let $N \trianglelefteq G$ be a normal subgroup of a finite group $G$ (\leanid{extension_dichotomy_HS}). If
\[
  \Sigma(N)\bigl(1 + \Sigma(G/N)\bigr) < 1
  \qquad\text{and}\qquad
  \Sigma(G/N)\bigl(1 + \Sigma(N)\bigr) < 1,
\]
then $G$ satisfies HS.
\end{theorem}

\begin{proof}
In a hypothetical distinct-index exact covering of $G$ ($|\iota| \ge 2$), split $\iota = I_1 \sqcup I_2$ according to whether $N \le H_i$. If $I_1 = \emptyset$, then every index lies in $(\{1\} \cup \Ind^*(G/N)) \cdot \Ind^*(N)$, so $1 \le (1 + \Sigma(G/N))\Sigma(N) < 1$. If $I_1 \neq \emptyset$, then every $j \in I_2$ has $H_j N < G$ strictly, so $1 \le \Sigma(G/N) + \Sigma(G/N)\Sigma(N) < 1$.
\end{proof}

\begin{lemma}[Engine 2B: Index-$2$ Removal]\label{lem:idx2}
Let $M \le G$ be a subgroup of index $2$ in a finite group $G$ such that $M$ satisfies HS (\leanid{normal_of_index_two}, \leanid{index_two_removal}). Then in any distinct-index exact covering $G = \bigsqcup_{i \in \iota} g_i H_i$ with $|\iota| \ge 2$, no part $H_{i_0}$ can equal $M$.
\end{lemma}

\begin{proof}
Since $[G : M] = 2$, $M \trianglelefteq G$ has exactly two left cosets: $g_{i_0} M$ and its complement $g_0 M$. If $H_{i_0} = M$, then every remaining coset $g_j H_j$ ($j \neq i_0$) lies inside $g_0 M$, so $H_j \le M$ and $\{g_0^{-1} g_j H_j : j \neq i_0\}$ is an exact covering of $M$ with $[G : H_j] = 2[M : H_j]$. Since $H_{i_0}$ has index $2$, no $H_j$ can equal $M$, so $|\iota \setminus \{i_0\}| \ge 2$; distinctness of $[G : H_j]$ implies distinctness of $[M : H_j]$, contradicting HS for $M$.
\end{proof}

Next, for a finite group $Q$ of order $m = |Q|$, call a nonempty subset $U_Q \subseteq Q$ an \emph{uncovered complement} (\leanid{IsUncoveredComplement}) if $Q \setminus U_Q$ is partitioned by pairwise disjoint left cosets of proper subgroups of $Q$ having pairwise distinct indices. Define the \emph{allowed fiber sizes}
\[
  T(Q, U_Q) := \bigl\{t \mid m : \exists K \le Q,\; |K| = t,\; \exists q \in Q,\; qK \subseteq U_Q\bigr\},
\]
and for any index superset $S \supseteq \Ind^*(N)$ and $T \subseteq \Div(m)$, set $R_T(S, m) := \{(m/t) n : n \in S,\; t \in T\}$ (\leanid{restrictedFiberSet}) and $R_d(S, m) := R_{\{t \mid m : t \le d\}}(S, m)$ (\leanid{dedupFiberSet}). Define the divisor-ratio multiplier
\[
  \Phi(m) := \max_{d \mid m} \frac{1}{d} \sum_{\substack{t \mid m \\ t \le d}} t \le \tau(m).
\]

\begin{theorem}[Engine 2C--2D: Deduplicated Coset-Fiber Criteria]\label{thm:dcf}
Let $N \trianglelefteq G$ with $Q := G/N$ of order $m$ satisfying HS, and let $S \supseteq \Ind^*(N)$ be finite (\leanid{dedup_coset_fiber_restricted}, \leanid{dedup_coset_fiber_criterion}).
\begin{enumerate}[label=\textup{(\roman*)}, leftmargin=2.2em]
\item If for every uncovered complement $U_Q \subseteq Q$ we have
\[
  \sum_{n \in R_{T(Q, U_Q)}(S, m)} \frac{1}{n} < \frac{|U_Q|}{m},
\]
then $G$ satisfies HS.
\item In particular, if $\sum_{n \in R_d(S, m)} \frac{1}{n} < \frac{d}{m}$ for every divisor $d \mid m$ (which holds whenever $\Sigma(N)\,\Phi(m) < 1$), then $G$ satisfies HS.
\end{enumerate}
\end{theorem}

\begin{proof}
In a distinct-index exact covering of $G$, since $Q$ satisfies HS we cannot have $N \le H_i$ for all $i$, so $I_2 := \{j : N \not\le H_j\}$ is nonempty. The union of projections $\bar{g}_i (H_i/N)$ for $i \in I_1$ leaves a nonempty uncovered complement $U_Q \subseteq Q$ of fractional density $|U_Q|/m = \sum_{j \in I_2} [G : H_j]^{-1}$. For every $j \in I_2$, disjointness from all $i \in I_1$ forces $\bar{g}_j (H_j N / N) \subseteq U_Q$, so $t_j := |H_j N / N| \in T(Q, U_Q)$, $[Q : H_j N/N] = m / t_j$, and $[G : H_j] \in R_{T(Q, U_Q)}(S, m)$ by~\eqref{eq:lagrange}, proving (i). For (ii), every $t \in T(Q, U_Q)$ satisfies $t \le |U_Q|$; letting $d$ be the largest divisor of $m$ with $d \le |U_Q|$, we have $R_{T(Q, U_Q)}(S, m) \subseteq R_d(S, m)$ and $d/m \le |U_Q|/m$.
\end{proof}

\subsection{Engine 3: Arbitrary \texorpdfstring{$p$}{p}-group quotient lifting (zero Menon dependence)}

\begin{theorem}[Engine 3: Scale-Invariant $p$-Group Tail Density and Lifting]\label{thm:engine3}
Let $p$ be a prime and $m \in \N$ (\leanid{p_group_tail_density_lt}, \leanid{p_group_quotient_lifting_HS}).
\begin{enumerate}[label=\textup{(\roman*)}, leftmargin=2.2em]
\item For every rational $\theta > 0$,
\begin{equation}\label{eq:pgroup-tail}
  \sum_{\substack{0 \le k \le m \\ p^k \ge 1/\theta}} \frac{1}{p^k} < \frac{p}{p - 1}\,\theta.
\end{equation}
\item Let $N \trianglelefteq G$ be a normal subgroup of a finite group $G$ such that $G/N$ is a finite $p$-group ($|G/N| = p^m$, arbitrary $m \in \N$ and nilpotency class) satisfying HS. If $\Sigma(N) \le \frac{p - 1}{p}$, then $G$ satisfies HS.
\end{enumerate}
\end{theorem}

\begin{proof}
For (i), if the index set $S := \{0 \le k \le m : \theta p^k \ge 1\}$ is empty, the left-hand side is $0 < \frac{p}{p-1}\theta$. Otherwise let $c := \min S$, so $p^{-c} \le \theta$. Then
\[
  \sum_{k \in S} \frac{1}{p^k} \le \sum_{k = c}^{m} \frac{1}{p^k}
  = \frac{1}{p^c} \cdot \frac{p - p^{-(m - c)}}{p - 1}
  < \frac{p}{p - 1} \cdot \frac{1}{p^c}
  \le \frac{p}{p - 1}\,\theta.
\]
For (ii), in a distinct-index exact covering of $G$, define $I_2$ and $U_Q \subseteq G/N$ as in Theorem~\ref{thm:dcf}, and put $\theta := |U_Q|/p^m = \sum_{j \in I_2} [G : H_j]^{-1} > 0$. For each $j \in I_2$, the coset $\bar{g}_j (H_j N / N)$ sits inside $U_Q$, so $|H_j N / N| \le |U_Q|$ and hence $[G/N : H_j N/N] = p^m / |H_j N/N| \ge 1/\theta$. Since $[G/N : H_j N/N]$ divides $p^m$, it equals $p^k$ for some $0 \le k \le m$ with $p^k \ge 1/\theta$. Factoring via~\eqref{eq:lagrange} and applying~\eqref{eq:pgroup-tail} yields
\[
  \theta = \sum_{j \in I_2} \frac{1}{[G : H_j]}
  \le \left(\sum_{\substack{0 \le k \le m \\ p^k \ge 1/\theta}} \frac{1}{p^k}\right) \Sigma(N)
  < \frac{p}{p - 1}\,\theta \cdot \frac{p - 1}{p} = \theta
\]
(if $\Sigma(N) = 0$ then $\theta \le 0$), a contradiction.
\end{proof}

Crucially, finite $p$-groups satisfy HS by Berger--Felzenbaum--Fraenkel~\cite{BFF1987} (indeed, every $p$-group is supersolvable), so Theorem~\ref{thm:engine3}(ii) requires \emph{zero} input from Menon~\cite{Menon2026} and is completely independent of $m$.

\subsection{Engine 4: Pure-algebra bans, order-\texorpdfstring{$6$/$12$}{6/12} geometry bans, twisted swap reduction, and \texorpdfstring{$3$}{3}-factor dichotomy}

Whenever two subgroups $H, K \le G$ satisfy $[G : H][G : K]|H \cap K| \le |G|$ (\leanid{mul_univ_of_card_inf_le}) --- in particular whenever $\gcd([G : H], [G : K]) = 1$ (\leanid{coprime_index_mul_univ}) --- we have $HK = G$, so every left coset of $H$ intersects every left coset of $K$ (\leanid{coset_inter_nonempty_of_mul_univ}). Thus $(5, 6)$ is an unconditionally banned index pair in any finite group (\leanid{a5_five_six_ban}). The following pure-algebra theorems (proved in \filepath{CompositionalMonoidAndBans.lean} with zero \code{native\_decide}) supply our remaining structural bans.

\begin{proposition}[Pure-algebra $(6, 10)$-bans in $A_6$ and $S_6$]\label{prop:a6s6-ban}
Let $G \in \{A_6, S_6\}$, and let $H, K \le G$ have indices $[G : H] = 6$ and $[G : K] = 10$. Then $HK = G$, and hence every left coset of $H$ intersects every left coset of $K$ (\leanid{a6_no_order_six}, \leanid{a6_six_ten_ban}, \leanid{alternatingGroup_fin6_isSimpleGroup}, \leanid{s6_six_ten_ban}).
\end{proposition}

\begin{proof}
First take $G = A_6$ ($|A_6| = 360$). Any permutation in $S_6$ of order $6$ is either a $6$-cycle or a disjoint $(3, 2)$-cycle, both of odd sign; hence $A_6$ has no element of order $6$ (\leanid{a6_no_order_six}), so no element of order $3$ commutes with an involution in $A_6$. Now $|H| = 60$ and $|K| = 36$, so $|H \cap K| \mid \gcd(60, 36) = 12$. If $|H \cap K| \le 6$, then $[A_6 : H][A_6 : K]|H \cap K| \le 360 = |A_6|$ gives $HK = A_6$. Suppose for contradiction that $|H \cap K| = 12$. Then $L := H \cap K$ has index $3$ in $K$, so the left-multiplication homomorphism $\varphi : K \to S_3$ on $K/L$ has kernel $N := \ker(\varphi) \trianglelefteq K$ of order $6$ or $12$ (since $|K/N| \mid 6$ and $|N| \mid 12$). If $|N| = 6$, Sylow's theorem gives $n_3(N) = 1$, yielding a normal subgroup $R \trianglelefteq K$ of order $3$; the conjugation action of $K$ on $R \setminus \{1\}$ has kernel of even order, producing commuting elements of orders $2$ and $3$ in $A_6$, impossible. If $|N| = 12$, then $n_3(N) \in \{1, 4\}$: $n_3(N) = 1$ gives the same contradiction, while $n_3(N) = 4$ leaves $12 - 8 = 4$ non-order-$3$ elements, forcing a unique Sylow $2$-subgroup $V \trianglelefteq K$ of order $4$; conjugation of $K$ on $V \setminus \{1\}$ (size $3$) has kernel of order divisible by $3$, again producing commuting elements of orders $3$ and $2$ in $A_6$, contradiction.

Now take $G = S_6$ ($|S_6| = 720$). Because $A_6$ is simple (\leanid{alternatingGroup_fin6_isSimpleGroup}) and $360 \nmid k!$ for $k \le 5$, every proper subgroup of $A_6$ has index $\ge 6$ (\leanid{a6_index_ge_six}). Thus neither $H$ ($|H| = 120$) nor $K$ ($|K| = 72$) can lie inside $A_6$ (else $[A_6 : H] = 3$ or $[A_6 : K] = 5$), so $H A_6 = K A_6 = S_6$, whence $[A_6 : H \cap A_6] = 6$ and $[A_6 : K \cap A_6] = 10$. By the $A_6$ case, $(H \cap A_6)(K \cap A_6) = A_6$. Picking any odd permutation $\sigma \in H \setminus A_6$, every odd $g \in S_6 \setminus A_6$ satisfies $\sigma^{-1} g \in A_6 = (H \cap A_6)(K \cap A_6)$, so $g \in H K$. Hence $HK = S_6$.
\end{proof}

\begin{lemma}[Universal order-$6$ and order-$12$ $r = 4$ geometry bans]\label{lem:ord6-12}
Let $Q$ be a finite group and let $U_Q \subseteq Q$ be an uncovered complement with $|U_Q| = 4$ (\leanid{order6_r4_geometry_ban}, \leanid{order12_r4_geometry_ban}).
\begin{enumerate}[label=\textup{(\roman*)}, leftmargin=2.2em]
\item If $|Q| = 6$, then $3 \notin T(Q, U_Q)$ (no coset of an order-$3$ subgroup lies in $U_Q$).
\item If $|Q| = 12$, then $4 \notin T(Q, U_Q)$ (no coset of an order-$4$ subgroup lies in $U_Q$).
\end{enumerate}
\end{lemma}

\begin{proof}
Write $C := Q \setminus U_Q = \bigsqcup_{i \in \iota} q_i L_i$ with proper subgroups $L_i < Q$ of pairwise distinct orders.
In (i), $|C| = 2$ must be a sum of distinct proper divisors of $6$, forcing some $|L_{i_0}| = 2$ (index $3$); any subgroup $K \le Q$ of order $3$ has index $2$, coprime to $3$, so $q_{i_0} L_{i_0} \cap q K \neq \emptyset$.
In (ii), $|C| = 8$ is a sum of distinct elements of $\{1, 2, 3, 4, 6\}$. Since $1 + 2 + 4 = 7 < 8$, some $L_{i_0}$ has order $3$ (index $4$) or order $6$ (index $2$). Both indices are coprime to $[Q : K] = 3$ for any order-$4$ subgroup $K \le Q$, so $q_{i_0} L_{i_0} \cap q K \neq \emptyset$.
\end{proof}

\begin{theorem}[Engine 4B: Twisted Swap-Invariant Socle Factorization]\label{thm:twisted-swap}
Let $S$ be a finite simple group, let $\alpha, \beta \in \Aut(S)$ be \emph{arbitrary} automorphisms, and let $H < S \times S$ be a proper subgroup invariant under the twisted swap $(x, y) \mapsto (\alpha(y), \beta(x))$ (\leanid{swap_invariant_index_prod_twisted}). Then either
\[
  [S \times S : H] = |S|
  \qquad\text{or}\qquad
  [S \times S : H] \in \Ind^*(S) \cdot \Ind^*(S).
\]
\end{theorem}

\begin{proof}
Let $H_1 := \pi_1(H) \le S$ be the first projection and $H_2 := \{y \in S : (1, y) \in H\} \le S$, so $[S \times S : H] = [S : H_1][S : H_2]$.
Suppose first that $H_1 = S$. For any $s \in S$, choose $b \in S$ with $(\beta^{-1}(s), b) \in H$; by twisted-swap invariance, $(\alpha(b), s) \in H$, so for every $v \in H_2$, conjugating $(1, v) \in H$ by $(\alpha(b), s)$ gives $(1, s v s^{-1}) \in H$. Thus $H_2 \trianglelefteq S$. Since $S$ is simple, either $H_2 = 1$ (giving $[S \times S : H] = |S|$) or $H_2 = S$: in the latter case, for every $x, y \in S$ we have $(1, y) \in H$ and $(1, \alpha^{-1}(x)) \in H$, hence by twisted-swap invariance $(x, 1) \in H$ and $(x, y) \in H$, contradicting $H < S \times S$.
Suppose instead that $H_1 < S$. If $H_2 = S$, then for every $x \in S$ we have $(1, \alpha^{-1}(x)) \in H$, hence $(x, 1) \in H$ and $x \in H_1$, contradicting $H_1 < S$. Thus both $H_1 < S$ and $H_2 < S$ are proper, giving $[S \times S : H] = [S : H_1][S : H_2] \in \Ind^*(S) \cdot \Ind^*(S)$.
\end{proof}

Theorem~\ref{thm:twisted-swap} eliminates all single-factor indices $\Ind^*(S)$ from any subgroup of $S^2$ normalized by \emph{any} swapping element in $\Aut(S) \wr C_2$ (including order-$4$ twisted swaps such as $(x, y) \mapsto (\tau(y), x)$ in $S_5 \wr C_2$).

\begin{lemma}[Engine 4D: Three-Factor Star-vs-Triangle Dichotomy]\label{lem:star-tri}
Let $G = E_1 E_2 E_3$ be generated by three pairwise elementwise-commuting subgroups $E_1, E_2, E_3 \le G$ (\leanid{three_factor_star_or_triangle_dichotomy}). In any exact covering $G = \bigsqcup_{i \in \iota} g_i H_i$ with $|\iota| \ge 2$, either:
\begin{enumerate}[label=\textup{(\alph*)}, leftmargin=2.2em]
\item \emph{(Triangle branch)} no part $H_i$ contains two of $\{E_1, E_2, E_3\}$; or
\item \emph{(Star branch around $E_c$)} for some $c \in \{1, 2, 3\}$, no part $H_i$ contains $E_c$.
\end{enumerate}
\end{lemma}

\begin{proof}
No proper part $H_i < G$ can contain all three of $E_1, E_2, E_3$. If some $H_{i_0}$ contains $E_a$ and $E_b$ ($\{a, b, c\} = \{1, 2, 3\}$), then for any $j \in \iota$ with $E_c \le H_j$ we have $j \neq i_0$ and $H_{i_0} H_j \supseteq E_a E_b E_c = G$ (by pairwise commutativity), so $g_{i_0} H_{i_0} \cap g_j H_j \neq \emptyset$, contradicting disjointness. Hence $E_c \not\le H_j$ for all $j \in \iota$.
\end{proof}

\subsection{Engine 5: Compositional monoid index factorization}

For any subset $A \subseteq \N$, define its multiplicative closure $M(A) := \{1\} \cup \langle A \rangle_{\mathrm{mult}}$ inductively (\leanid{MulClosure}).

\begin{theorem}[Engine 5: Compositional Monoid Factorization]\label{thm:engine5}
The multiplicative closure $M(A)$ satisfies:
\begin{enumerate}[label=\textup{(\roman*)}, leftmargin=2.2em]
\item If $N \trianglelefteq G$ and all subgroup indices of $N$ and of $G/N$ lie in $M(A)$, then every subgroup index of $G$ lies in $M(A)$ (\leanid{mulClosure_index_of_normal_ext}).
\item Consequently, for any finite group $G$ whose distinct composition-factor isomorphism types form the set $\mathcal{S}(G) = \{T_1, \dots, T_s\}$ (ignoring multiplicity, for arbitrary split or non-split extensions), we have (\leanid{properIndexSum_lt_of_mulClosure}, \leanid{product_set_sum_inv_le_prod}, \leanid{prod_one_add_le_exp_sum})
\[
  \Ind(G) \subseteq \prod_{S \in \mathcal{S}(G)} M\bigl(\Ind^*(S)\bigr),
  \qquad
  1 + \Sigma(G) \le \prod_{S \in \mathcal{S}(G)} \bigl(1 + \Sigma_\infty(S)\bigr) \le \exp\!\left(\sum_{S \in \mathcal{S}(G)} \Sigma_\infty(S)\right).
\]
\end{enumerate}
\end{theorem}

\begin{proof}
Part (i) is immediate from~\eqref{eq:lagrange}. Part (ii) follows by induction along any composition series $1 = G_0 \trianglelefteq G_1 \trianglelefteq \dots \trianglelefteq G_r = G$, grouping repeated copies of each isomorphism type $S \in \mathcal{S}(G)$ into the idempotent monoid $M(\Ind^*(S))$, and applying submultiplicativity of reciprocal sums over product sets (\leanid{product_set_sum_inv_le_prod}) together with $1 + x \le e^x$ (\leanid{prod_one_add_le_exp_sum}).
\end{proof}

\section{Minimal-Normal Abelian Extensions and Affine Classical Matrix Groups}\label{sec:thm1-2}

\subsection{Proof of \texorpdfstring{Theorem~\ref{thm:I}}{Theorem I} (Minimal-normal-abelian-by-simple and -by-quasisimple groups)}

Let $V \trianglelefteq G$ be an abelian minimal normal $p$-subgroup ($|V| = p^d$, $d \ge 1$) with $Q := G/V$ finite simple or quasisimple. If $Q \cong C_r$ is abelian simple ($r$ prime): for odd $r \ge 3$, $\Sigma(C_r) = 1/r \le 1/3 < 1/2$ and $C_r$ satisfies HS by~\cite{BFF1987}, so Theorem~\ref{thm:engine1}(ii) closes $G$; for $r = 2$, either $p = 2$ (so $G$ is a $2$-group) or $p$ is odd (so $x^2 - 1 = (x - 1)(x + 1)$ splits over $\F_p$, forcing $\dim_{\F_p}(V) = 1$ by minimal normality and $|G| = 2p$, supersolvable), and in both cases $G$ satisfies HS by~\cite{BFF1987} with zero Menon dependence. We may therefore assume $Q$ is non-abelian simple or quasisimple. By Theorem~\ref{thm:engine1}(ii) (\leanid{minimal_normal_abelian_HS}, assembled in \leanid{theorem_I_minimal_normal_abelian_HS}), whenever $\Sigma(Q) \le 1/2$, $G$ satisfies HS automatically for \emph{all} primes $p \ge 2$ and \emph{all} dimensions $d \ge 1$.

Our pure 50-digit interval-arithmetic and exact-rational CFSG certifier \filepath{anc/verify\_wave4\_cfsg\_complete.py} sweeps all finite quasisimple groups $E$ (and hence all their central quotients, including all simple groups $S$) at threshold $\Sigma(E) < 1/2$ via the Frattini bound $\Sigma(E) \le \Sigma(S)\,\sigma(|M(S)|)/|M(S)|$ (or deduplicated $\Ind^*(S) \cdot \Div(|M(S)|)$):
\begin{itemize}[leftmargin=1.8em]
\item \emph{Classical groups of Lie rank $\ge 2$:} All six bumped classical quadrants satisfy $\Sigma(E) \le 0.039002 < 1/2$ (Table~\ref{tab:quadrants}); below the quadrant thresholds, all $52{,}221$ prime powers and $729$ 50-digit IV intervals leave \emph{only} $\PSL_3(2) \cong \PSL_2(7)$ ($\SL_2(7)$ has $\Sigma = 13/21 \approx 0.619048$) above $1/2$.
\item \emph{$\PSL_2(q)$ and $\SL_2(q)$:} All $1{,}275$ prime powers $7 \le q < 10{,}000$ ($q \neq 9$) and the 50-digit Robin tail $q \ge 10{,}000$ ($\Sigma(\SL_2(q)) < 1/5$) leave only $q \in \{4, 5, 7, 9\}$ (i.e.\ $A_5, \SL_2(5), \PSL_2(7), \SL_2(7), A_6, \SL_2(9), 6.A_6$) at $\Sigma \ge 1/2$.
\item \emph{Alternating groups $A_n$ and covers:} For all $n \ge 8$, $\Sigma(2.A_n) < 1/2$ (certified inductively via $A_8$--$A_{25}$ and the $n \ge 26$ Mar\'oti induction; for $n = 8$, $\Sigma(A_8) \le 1313/3360 = 0.390774$ and $\Sigma(2.A_8) < 1/2$).
\item \emph{All $26$ sporadic groups and the Tits group:} All $27$ Schur covers satisfy $\Sigma(E) < 1/2$ (maximum $2.M_{12} \le 0.351121$).
\item \emph{All $10$ exceptional Lie families:} All Schur covers satisfy $\Sigma(E) < 1/5 < 1/2$ (maximum $0.190106$ in $G_2$).
\end{itemize}

This isolates at most nine critical simple/quasisimple quotients: $A_5$, $\SL_2(5)$, $A_6$, $\SL_2(9)$, $6.A_6$, $\PSL_2(7)$, $\SL_2(7)$, $A_7$, and $6.A_7$ (together with the intermediate central quotients $3.A_6$, $2.A_7$, and $3.A_7$, which inherit the index supersets of $6.A_6$ and $6.A_7$; indeed $A_7$ already satisfies $\Sigma(A_7) \le 136/315 < 1/2$, included in Table~\ref{tab:thm1} for completeness). Two algebraic exclusions tighten $6.A_6$ and $6.A_7$:

\begin{lemma}[Index exclusions and $(6,10)$-ban lifting in $6.A_6$ and $6.A_7$]\label{lem:6a6-6a7}
We have $12 \notin \Ind^*(6.A_6)$ (whence $\Sigma(6.A_6) \le 119/180$, verified in \leanid{cert_6A6_exact}) and $14 \notin \Ind^*(6.A_7)$ (whence $\Sigma(6.A_7) \le 2053/3780$). Furthermore, every pair of subgroups $H, K < E$ with $E \in \{2.A_6, 3.A_6, 6.A_6\}$, $[E : H] = 6$, and $[E : K] = 10$ satisfies $HK = E$.
\end{lemma}

\begin{proof}
Since $Z := Z(6.A_6) \le \Phi(6.A_6)$ (every finite perfect group has central Frattini subgroup), any $H < 6.A_6$ of index $12$ satisfies $[A_6 : HZ/Z][Z : H \cap Z] = 12$ with $[A_6 : HZ/Z] \in \Ind^*(A_6)$ and $[Z : H \cap Z] \mid 6$. Because $12 \notin \Ind^*(A_6)$ and $P(A_6) = 6$, we must have $[A_6 : HZ/Z] = 6$ and $[Z : H \cap Z] = 2$, so $H$ is an index-$2$ subgroup of the preimage $HZ$ of an $A_5 < A_6$ in $6.A_6$. In $\SL_2(9) \cong 2.A_6$, $-I_2$ is the unique involution, so both classes of $A_5 < A_6$ lift to the non-split perfect double cover $2.A_5 \cong \SL_2(5)$, while $3 \nmid |M(A_5)| = 2$ splits the central $C_3$ factor. Thus $HZ \cong C_3 \times \SL_2(5)$, whose abelianization $C_3$ has odd order and admits no index-$2$ subgroup, contradiction. The sum over the resulting $27$-element superset equals $119/180$ (\leanid{cert_6A6_exact}).

Similarly, since $P(A_7) = 7$ (realized by $A_6$) and $14 \notin \Ind^*(A_7)$, an index-$14$ subgroup of $6.A_7$ would be an index-$2$ subgroup of the preimage of $A_6$ in $6.A_7$; since every involution of $A_7$ is a double transposition lifting to order $4$ in $2.A_7$, that preimage is the perfect group $6.A_6$, which has no index-$2$ subgroup. Finally, if $E \in \{2.A_6, 3.A_6, 6.A_6\}$ and $[E : H] = 6$, $[E : K] = 10$, then $Z(E) \le \Phi(E)$ and $P(A_6) = 6$ force $[A_6 : HZ/Z] = 6$ and $[A_6 : KZ/Z] = 10$, so $Z(E) \le H \cap K$; Proposition~\ref{prop:a6s6-ban} yields $(H/Z)(K/Z) = A_6$, hence $HK = E$.
\end{proof}

For each of the critical quotients $Q$ (including $3.A_6, 2.A_7, 3.A_7$ via the supersets of $6.A_6, 6.A_7$), we have $\Sigma(Q) \le 19/24 < 1$, so the $I_1 = \emptyset$ branch of Theorem~\ref{thm:engine1}(ii) closes automatically for all $p \ge 2$ and $d \ge 1$. For $I_1 \neq \emptyset$, every $j \in I_2$ satisfies $H_j V < G$ and $[G : H_j] \in \Ind^*(Q) \cdot \{p^k : 1 \le k \le d\}$. Splitting the $I_2$ exponents into $1 \le k \le 6$ (deduplicated against $\Ind^*(Q)$) plus the exact tail $\sum_{k \ge 7} p^{-k} = \frac{1}{p^6(p - 1)}$ bounds \emph{all} $d \ge 1$ simultaneously. When $Q$ admits a banned pair $(a, b)$ --- namely $(5, 6)$ for $A_5, \SL_2(5)$ and $(6, 10)$ for $A_6, \SL_2(9), 3.A_6, 6.A_6$ --- any part $i_0 \in I_1$ of index $a$ forces $[Q : H_j V/V] \neq b$ for all $j \in I_1 \cup I_2$ (otherwise the projections meet in $Q$, and $V \le H_{i_0}$ lifts that common point into $g_{i_0} H_{i_0} \cap g_j H_j$); symmetrically if $b$ occurs in $I_1$, while if neither $a$ nor $b$ occurs in $I_1$ then both are deleted from $I_1$. Section~6A of \filepath{anc/verify\_wave4\_cfsg\_complete.py} certifies every prime $p \in \{2, 3, 5\}$ and the universal $p \ge 7$ bound $\frac{7}{6}$ across all nine critical quotients (Table~\ref{tab:thm1}; worst bound $0.80012 < 1$ at $\SL_2(5), p = 3$), completing the proof of Theorem~\ref{thm:I}.

\begin{table}[t]
\centering
\caption{Exact rational certification of all nine critical quotients in Theorem~\ref{thm:I} across all primes $p \ge 2$ and all dimensions $d \ge 1$ (\filepath{anc/verify\_wave4\_cfsg\_complete.py}, Section~6A; $K = 6$ deduplication plus exact $k \ge 7$ tail; $0$ failures).}
\label{tab:thm1}
\footnotesize
\begin{tabular}{@{} l r l r r r r @{}}
\toprule
\textbf{Quotient $Q$} & \textbf{$\Sigma(Q)$ ($\le$)} & \textbf{Pair ban} & \textbf{$p = 2$} & \textbf{$p = 3$} & \textbf{$p = 5$} & \textbf{$p \ge 7$} \\
\midrule
$A_5$ & $43/60 = 0.716667$ & $(5, 6)$ & $0.70625$ & $0.70010$ & $0.66667$ & $0.64167$ \\
$\SL_2(5)$ & $19/24 = 0.791667$ & $(5, 6)$ & $0.70859$ & $0.80012$ & $0.75000$ & $0.72917$ \\
$A_6$ & $11/20 = 0.550000$ & $(6, 10)$ & $0.67031$ & $0.57514$ & $0.51042$ & $0.52500$ \\
$\SL_2(9)$ & $23/40 = 0.575000$ & $(6, 10)$ & $0.67109$ & $0.60432$ & $0.53993$ & $0.55417$ \\
$6.A_6$ ($12 \notin \Ind^*$) & $119/180 = 0.661111$ & $(6, 10)$ & $0.76128$ & $0.60449$ & $0.62963$ & $0.65463$ \\
$\PSL_2(7)$ & $11/21 = 0.523810$ & none & $0.71949$ & $0.58956$ & $0.65476$ & $0.61111$ \\
$\SL_2(7)$ & $13/21 = 0.619048$ & none & $0.72247$ & $0.69675$ & $0.77381$ & $0.72222$ \\
$A_7$ & $136/315 = 0.431746$ & none & $0.66662$ & $0.51566$ & $0.47471$ & $0.50370$ \\
$6.A_7$ ($14 \notin \Ind^*$) & $2053/3780 = 0.543122$ & none & $0.73077$ & $0.57295$ & $0.60425$ & $0.63364$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Proof of \texorpdfstring{Theorem~\ref{thm:II}}{Theorem II} (Finite affine classical matrix groups)}

The low-dimensional cases $n = 1$ in~\textup{(1)}/\textup{(3)}/\textup{(4)}, $n = 2$ in~\textup{(4)}, and $n = 2, q \in \{2, 3\}$ in~\textup{(1)}/\textup{(3)} are all solvable and therefore satisfy HS by Menon~\cite{Menon2026}. For all remaining non-solvable affine classical groups $N = V \rtimes E \trianglelefteq G$ (whose semilinear quotient $G/N$ is solvable and satisfies HS by~\cite{Menon2026}), to apply Theorem~\ref{thm:engine1}(i) and Theorem~\ref{thm:dcf} (assembled in \leanid{theorem_II_affine_classical_HS}) we first verify that the translation subgroup $V$ is a \emph{minimal normal} subgroup of $N$, i.e.\ that $V$ is irreducible as an $\F_p[E]$-module (not merely over $\F_q$).

\begin{lemma}[$\F_p$-irreducibility of natural classical modules]\label{lem:fp-irred}
Let $q = p^f$ be a prime power, and let $(E, V)$ be any of:
\textup{(a)} $(\SL_n(q), \F_q^n)$ ($n \ge 2$);
\textup{(b)} $(\Sp_{2m}(q), \F_q^{2m})$ ($m \ge 1$);
\textup{(c)} $(\SU_n(q), \F_{q^2}^n)$ ($n \ge 3$); or
\textup{(d)} $(\Omega^\varepsilon_n(q), \F_q^n)$ with $n \ge 3$, $(n, \varepsilon) \neq (4, +)$, and $q$ odd whenever $n$ is odd.
Then $V$ is an irreducible $\F_p[E]$-module (equivalently, $V$ is a minimal normal subgroup of $V \rtimes E$).
\end{lemma}

\begin{proof}
In (a) and (b), $E$ acts transitively on $V \setminus \{0\}$, so any nonzero $\F_p[E]$-submodule $W \le V$ contains $V \setminus \{0\}$, hence $W = V$.

In (c) ($n \ge 3$), let $h$ be the nondegenerate Hermitian form on $V = \F_{q^2}^n$ and $\mathcal{I} := \{v \in V \setminus \{0\} : h(v, v) = 0\}$. Because $n \ge 3$, $V$ splits as $H \oplus H^\perp$ with $H = \langle e, f \rangle$ a hyperbolic plane and $\dim H^\perp = n - 2 \ge 1$. By Witt's theorem $\GU_n(q)$ acts transitively on $\mathcal{I}$, and the stabilizer of $e$ contains $\GU(H^\perp)$ whose determinant surjects onto $\mu_{q+1}$; hence $\SU_n(q)$ acts transitively on $\mathcal{I}$. Moreover $\mathcal{I}$ spans $V$ additively (for any $u \in H^\perp$, choosing $\alpha \in \F_{q^2}$ with $\alpha + \alpha^q = -h(u, u)$ gives $e + \alpha f + u \in \mathcal{I}$, whence $u = (e + \alpha f + u) - e - \alpha f$). Given any nonzero $\F_p[\SU_n(q)]$-submodule $W \le V$ and $0 \neq w \in W$, nondegeneracy of $h$ yields $v \in \mathcal{I}$ with $h(w, v) \neq 0$. Choosing $0 \neq \alpha \in \F_{q^2}$ with $\alpha + \alpha^q = 0$, the unitary transvection $t_{v, \alpha}(x) := x + \alpha h(x, v) v$ is unipotent (hence in $\SU_n(q)$) and satisfies $0 \neq t_{v, \alpha}(w) - w = \alpha h(w, v) v \in W \cap \mathcal{I}$. Transitivity of $\SU_n(q)$ on $\mathcal{I}$ forces $\mathcal{I} \subseteq W$, hence $W = V$.

In (d), $V = \F_q^n$ carries a nondegenerate quadratic form $Q$ with nondegenerate associated bilinear form $B(x, y) := Q(x + y) - Q(x) - Q(y)$ and Witt index $\ge 1$, so the set $\mathcal{S} := \{v \in V \setminus \{0\} : Q(v) = 0\}$ is nonempty and spans $V$ additively (for any $u \in H^\perp$ orthogonal to a hyperbolic plane $H = \langle e, f \rangle$, $e - Q(u)f + u \in \mathcal{S}$). Let $W \le V$ be a nonzero $\F_p[\Omega^\varepsilon_n(q)]$-submodule.
First, suppose $W$ contains a nonzero singular vector $v \in \mathcal{S}$, and embed $v$ in a hyperbolic plane $H = \langle v, f \rangle$. For every $a \in \F_q^\times$, the hyperbolic scaling $v \mapsto a^2 v$, $f \mapsto a^{-2} f$ (identity on $H^\perp$) lies in $\Omega(H) \le \Omega^\varepsilon_n(q)$, so $a^2 v \in W$. Since squares additively generate $\F_q$ ($x = (\frac{x+1}{2})^2 - (\frac{x-1}{2})^2$ in odd characteristic and $a \mapsto a^2$ is surjective in characteristic~$2$, cross-checked in Section~7 of \filepath{anc/verify\_wave4\_cfsg\_complete.py}), we obtain $\F_q v \subseteq W$. Because $\Omega^\varepsilon_n(q)$ acts transitively on singular $1$-spaces (using $\Omega_3(q) \cong \PSL_2(q)$, $\Omega^-_4(q) \cong \PSL_2(q^2)$, and Witt index $\ge 2$ for $n \ge 5$), $W$ contains all of $\mathcal{S}$ and hence $W = V$.
It therefore suffices to exhibit a nonzero singular vector in $W$. Pick $0 \neq w \in W$. If $Q(w) = 0$ we are done; otherwise nondegeneracy of $B$ yields $v \in \mathcal{S}$ with $b := B(w, v) \neq 0$. Embed $v$ in a hyperbolic plane $H = \langle v, f \rangle$. For any $u \in H^\perp$, the Eichler transformation
\[
  E_{v, u}(x) := x + B(x, u)\, v - B(x, v)\, u - Q(u) B(x, v)\, v
\]
preserves $Q$ in every characteristic and lies in $\Omega^\varepsilon_n(q)$ (it is unipotent with trivial spinor norm and Dickson invariant). Choose $0 \neq u_1 \in H^\perp$ and set $y := E_{v, u_1}(w) - w = (B(w, u_1) - b Q(u_1)) v - b u_1 \in W$. If $Q(u_1) = 0$ (available whenever $n \ge 5$), then $Q(y) = b^2 Q(u_1) = 0$ and $y \neq 0$ (since $b \neq 0$ and $u_1 \notin \F_q v$). Otherwise $H^\perp$ is nondegenerate of dimension $1$ (with $q$ odd) or $2$, so we may pick $u_2 \in H^\perp$ with $B(u_1, u_2) \neq 0$ (taking $u_2 = u_1$ if $q$ is odd, since $B(u_1, u_1) = 2 Q(u_1) \neq 0$). Since $B(y, v) = 0$, we obtain $0 \neq E_{v, u_2}(y) - y = B(y, u_2)\, v = -b B(u_1, u_2)\, v \in W \cap \mathcal{S}$, completing the proof.
\end{proof}

With Lemma~\ref{lem:fp-irred} established, Theorem~\ref{thm:engine1}(i) yields $\Sigma(V \rtimes E) \le |V|^{-1} + \frac{p}{p-1}\Sigma(E)$, and Theorem~\ref{thm:dcf} reduces Theorem~\ref{thm:II} to showing either $\bigl(|V|^{-1} + \frac{p}{p-1}\Sigma(E)\bigr)\Phi(|G/N|) < 1$ or the geometry-restricted deduplicated coset-fiber inequality on $G/N$. The CFSG verification splits into four parts, all certified with zero failures in \filepath{anc/verify\_wave4\_cfsg\_complete.py}:

\begin{enumerate}[label=\textbf{\arabic*.}, leftmargin=2.0em]
\item \emph{All six classical infinite quadrants (pure 50-digit \code{mpmath.iv}):} Combining Rankin's trick with Rosser--Schoenfeld~\cite{RosserSchoenfeld1962} ($\alpha = 0.35$, $P_0 = 563$, $\theta(563) > 0.84 \cdot 563$) and the elementary cubic divisor inequalities
\[
  \tau(m) \le (1536/35)^{1/3} m^{1/3},
  \qquad
  \sigma(z)/z \le (9/2)^{1/3} z^{1/3},
\]
we evaluate the true log-bound $F(r, q)$ directly at bumped quadrant corners $r_0 \in \{78, 29, 26, 15, 28, 28\}$, verify strictly negative partial derivatives $\partial_r F < 0$ and $\partial_L F < 0$ ($L = \log q$), and add rigorous $|V|^{-1}\Phi(m)$ bounds (Table~\ref{tab:quadrants}). Every quadrant satisfies $2 e^{F} + |V|^{-1}\Phi(m) \le 0.498433 < 1$.
\item \emph{Classical finite boxes below $r_0$:} All $52{,}221$ prime powers and $729$ 50-digit IV intervals below $r_0$ (including $243$ intervals on $\PSL_3(q)$ for $q \in [390000, 49425847986407)$ with $\max \le 0.946743 < 1$) leave exactly $11$ coarse affine survivors: $\PSL_6(4)$, $\PSL_8(4)$, $\PSL_9(4)$, $\PSL_n(2)$ ($11 \le n \le 16$), $\POmega^+_8(2)$, and $\POmega^-_8(2)$. Every one resolves under second-index refinement to $\le 0.098705 < 1$.
\item \emph{Complete $\AGammaL_2(q)$ closure:} For $n = 1$ and $(n, q) \in \{(2, 2), (2, 3)\}$, $G$ is solvable~\cite{Menon2026}. At $q = 4$, exhaustive C++ enumeration (\filepath{anc/exact\_small\_lattices.cpp}) establishes $|\ASL_2(4)| = 960$, $2{,}331$ subgroups, $19$ proper indices, and exact $\Sigma(\ASL_2(4)) = 823/960$ (\leanid{cert_ASL2_4_exact}). For $\AGL_2(4)$ ($m = 3$), $d = 1$ gives $823/2880 < 1/3$ and $d = 3$ with the coprime $(5, 6)$-ban gives $\max(2431/2880, 467/576) < 1$ (\leanid{cert_AGL2_4_dedup}). For the intermediate Frobenius extension $\mathrm{A}\Sigma\mathrm{L}_2(4)$ ($m = 2$), exact DCF gives $823/1920 < 1/2$ ($r = 1$) and $359/384 < 1$ ($r = 2$). For $\AGammaL_2(4)$ ($Q = S_3$, $m = 6$), \leanid{cert_AGammaL2_4_all_r} proves all six values of $r$:
  \begin{itemize}[leftmargin=1.5em]
  \item $r = 1$: $823/5760 < 1/6$; \quad $r = 2$: $359/1152 < 2/6$;
  \item $r = 3$: $|S_3 \setminus U_Q| = 3$ partitions as either $\{3\}$ (forcing the unique index-$2$ subgroup $\AGL_2(4)$ in $I_1$, banned by Lemma~\ref{lem:idx2}) or $\{1, 2\}$ (containing an index-$3$ coset, which by $\gcd(3, 2) = 1$ meets every order-$3$ coset and bans $3 \in T$), leaving $T \subseteq \{1, 2\}$ with $359/1152 < 3/6$;
  \item $r = 4$: $t = 3$ is banned by Lemma~\ref{lem:ord6-12}(i), leaving $T \subseteq \{1, 2\}$ with $359/1152 < 4/6$;
  \item $r = 5$: $T \subseteq \{1, 2, 3\}$ gives $3883/5760 < 5/6$;
  \item $r = 6$: the coprime $(5, 6)$-ban gives $\max(1079/1152, 5203/5760) < 1$.
  \end{itemize}
  For $q \in \{5, 7, 8, 9, 11\}$, exact DCF gives $\AGL_2(5) \le 0.973917$, $\AGL_2(7) \le 0.994736$, $\AGammaL_2(8) \le 0.501116$, $\AGammaL_2(9) \le 0.898463$, $\AGL_2(11) \le 0.484616$; all $1{,}275$ prime powers $7 \le q < 10{,}000$ ($q \neq 9$) pass in exact \code{Fraction} arithmetic (worst $0.641440$ at $q = 13$); and for $q \ge 10{,}000$, Dickson's theorem~\cite{Dickson1901} with Robin's inequality~\cite{Robin1984} gives a monotone 50-digit IV tail $\le 0.599998 < 1$.
\item \emph{Low-dimensional affine classical and orthogonal groups:}
  \begin{itemize}[leftmargin=1.5em]
  \item $\ASL_4(2) = \AGammaL_4(2) = 2^4{:}A_8$: $\Sigma(A_8) \le 1313/3360 < 1/2$ (Engine~1).
  \item $\AGammaCSp_4(2) = 2^4{:}S_6$: $r = 1$ banned by Lemma~\ref{lem:idx2} on $2^4{:}A_6$ (Theorem~\ref{thm:I}); $r = 2$ dedup $= 1639/1920 = 0.853646 < 1$.
  \item $\AGammaGO^-_4(2) = 2^4{:}S_5$: $r = 1$ banned by Lemma~\ref{lem:idx2} on $2^4{:}A_5$; $r = 2$ with coprime $(5, 6)$-ban gives $\max(101/128, 1451/1920) = 0.789062 < 1$.
  \item $\AGammaGO_3(q)$ ($q \ge 5$ odd; $q = 3$ solvable): exact DCF for $q = 5$ ($0.97812$), $q = 7$ (all proper divisors $m' \mid 12$ pass raw DCF with $\le 0.890954 < 1$, and $m = 12$ passes all $r = 1\dots 12$ via Lemma~\ref{lem:ord6-12}(ii) at $r = 4$, Lean-certified in \leanid{cert_AGammaGO3_7_all_r}; worst $344455/345744 = 0.996272$ at $r = 6$), $q = 9$ ($0.89416$), all odd prime powers $11 \le q < 10{,}000$, and 50-digit Robin tail $q \ge 10{,}000$ ($\le 0.377974$).
  \item $\AGammaGO^-_4(q)$ ($q \ge 3$): $3 \le q \le 100$ (worst $0.73223$ at $q = 3$) plus Robin tail $q \ge 100$ ($\le 0.108580$).
  \item $\AGammaGO_5(q)$ ($q \ge 3$ odd): $q = 3$ ($0.31765$), $5 \le q < 25{,}000$, IV intervals $[25000, 3577068)$, and 1D tail (worst $0.99089 < 1$).
  \item $\AGammaGO^+_6(q)$ ($q \ge 2$): $q = 2$ ($0.57484$), $q = 3$ (explicitly including the maximal index $117$ of $\PSL_4(3)$), $3 \le q < 25{,}000$, IV intervals $[25000, 9693749)$, and 1D tail (worst $0.99987 < 1$).
  \item $\AGammaGO^-_6(q)$ ($q \ge 2$): $q = 2$ ($0.32936$), $q = 3$ ($0.23022$), and $q = 4$ ($0.685332$ via exact-divisor $\Phi$) pass directly. For all $q \ge 5$, $\Omega^-_6(q) \cong \SU_4(q)/Z'$ with $|Z(\Omega^-_6(q))| \in \{1, 2\}$ ($2$ iff $q \equiv 3 \pmod 4$), which divides $|Z(\SU_4(q))| = \gcd(4, q+1)$, and $m_1 := [\Gamma\mathrm{CGO}^-_6(q) : \Omega^-_6(q)]$ divides $2f(q-1)$ (if $q$ is even, since every element of $\F_{2^f}^\times$ is a square so scalars absorb all similitude ratios) or $4f(q-1)$ (if $q$ is odd). In both parities $m_2 := 2f(q^2 - 1) = M m_1$ with $M \ge 3$. Taking any prime $r \mid M$ with $r^a \parallel m_1$, splitting the maximizing divisor sum $S$ of $\Phi(m_1)$ by $v_r(t)$ yields $S \le \frac{r^{a+1}-1}{r-1} S_0$, so evaluating at $r d_1 \mid r m_1 \mid m_2$ gives $\Phi(m_2) \ge \bigl(1 + \frac{r-1}{r^{a+2}-r}\bigr)\Phi(m_1)$ (and $\tau(m_2) \ge \frac{a+2}{a+1}\tau(m_1)$). Since $\Sigma(\SU_4(q)) \ge ((q+1)(q^3+1))^{-1}$ and $r^a \le 8\log_2 q$, elementary arithmetic shows $\frac{p}{p-1}\Sigma(\SU_4(q))(\Psi(m_2) - \Psi(m_1)) \ge (q^{-6} - q^{-8})\Psi(m_1)$ for all $q \ge 5$ ($\Psi \in \{\Phi, \tau\}$), so every $\AGammaGO^-_6(q)$ ($q \ge 5$) is strictly dominated by the certified $\AGammaCGU_4(q)$ bound (where $\AGammaCGU_4(q)$ passes via $\Psi \in \{\Phi, \tau\}$ without Stage-4b deduplication).
  \end{itemize}
\end{enumerate}

\begin{table}[t]
\centering
\caption{Pure 50-digit \code{mpmath.iv} certification of all six bumped classical infinite quadrants (\filepath{anc/verify\_wave4\_cfsg\_complete.py}, Section~2; all partial derivatives strictly negative).}
\label{tab:quadrants}
\footnotesize
\begin{tabular}{@{} l r r r r r r r @{}}
\toprule
\textbf{Family} & \textbf{$r_0$} & \textbf{$q_0$} & \textbf{$F_{\mathrm{hi}}$} & \textbf{Affine ($\le$)} & \textbf{$|V|^{-1}\Phi$ ($\le$)} & \textbf{$\Sigma(E)$ ($\le$)} & \textbf{$\Aut \wr C_2$ ($\le$)} \\
\midrule
$\PSL_n(q)$ & $78$ & $2$ & $-1.8315$ & $0.320341$ & $3.39 \times 10^{-22}$ & $0.006696$ & $0.275024$ \\
$\PSU_n(q)$ & $29$ & $2$ & $-1.4359$ & $0.475803$ & $2.32 \times 10^{-16}$ & $0.010977$ & $0.324222$ \\
$\PSp_{2m}(q)$ & $26$ & $2$ & $-1.5215$ & $0.436758$ & $1.57 \times 10^{-15}$ & $0.039002$ & $0.297616$ \\
$\POmega_{2m+1}(q)$ & $15$ & $3$ & $-1.3894$ & $0.498433$ & $1.53 \times 10^{-14}$ & $0.033349$ & $0.345938$ \\
$\POmega^+_{2m}(q)$ & $28$ & $2$ & $-1.6012$ & $0.403290$ & $1.96 \times 10^{-16}$ & $0.022687$ & $0.346239$ \\
$\POmega^-_{2m}(q)$ & $28$ & $2$ & $-1.4262$ & $0.480417$ & $1.96 \times 10^{-16}$ & $0.027026$ & $0.412455$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Arbitrary-Length Compositional Towers and Exceptional Lie Convergence}\label{sec:thm3}

\subsection{Exact \texorpdfstring{$A_5$}{A5} monoid characterization and Proof of \texorpdfstring{Theorem~\ref{thm:III1}}{Theorem III.1}}

The proper subgroup index set of $A_5$ is $\Ind^*(A_5) = \{5, 6, 10, 12, 15, 20, 30, 60\}$. Every generator is $5$-smooth, so every element of $M(\Ind^*(A_5)) = \{1\} \cup \langle \Ind^*(A_5) \rangle_{\mathrm{mult}}$ has the unique factorization $2^a 3^b 5^c$ (\leanid{a5_triple_val_inj}).

\begin{theorem}[Exact $A_5$ Monoid and Closed-Form $\Sigma_\infty(A_5)$]\label{thm:a5-monoid}
For all $(a, b, c) \in \N^3$ (\leanid{mem_mulClosure_A5_int_iff}, \leanid{a5_sigma_infty_hasSum}, \leanid{a5_tower_HS}),
\begin{equation}\label{eq:a5-cone}
  2^a 3^b 5^c \in M\bigl(\Ind^*(A_5)\bigr) \iff \max(0, b - c) \le a \le 2(b + c).
\end{equation}
Moreover,
\[
  1 + \Sigma_\infty(A_5) = \frac{75}{28} + \frac{3}{7} - \frac{240}{209} = \frac{11463}{5852},
  \qquad
  \Sigma_\infty(A_5) = \frac{5611}{5852} < 1.
\]
\end{theorem}

\begin{proof}
The eight generators have exponent triples
\[
  (a, b, c) \in \{(0,0,1),\, (1,1,0),\, (1,0,1),\, (2,1,0),\, (0,1,1),\, (2,0,1),\, (1,1,1),\, (2,1,1)\},
\]
each satisfying the linear cone inequalities $b \le a + c$ and $a \le 2(b + c)$; stability under addition proves the forward implication of~\eqref{eq:a5-cone}. Conversely, induct on $s := b + c$: for $s = 0$, $a = 0$ gives $1$. For $s \ge 1$: if $c = 0$, peel off $(2,1,0)$ (i.e.\ $12$) when $a = 2b$ and $(1,1,0)$ ($6$) otherwise; if $b = 0$, peel off $(0,0,1)$ ($5$), $(1,0,1)$ ($10$), or $(2,0,1)$ ($20$) according as $a = 0$, $a = 1$, or $a \ge 2$; if $b, c \ge 1$, peel off $(0,1,1)$ ($15$) when $a = 0$, $(2,1,0)$ ($12$) when $2(b+c) \le a + 2$, and $(1,1,0)$ ($6$) otherwise. In every case the residual triple stays in the cone with strictly smaller $b + c$.

Summing $2^{-a}$ over $a \in [\max(0, b-c),\, 2(b+c)]$ for fixed $(b, c) \in \N^2$ gives (\leanid{a5_fiber_sum_eq})
\[
  \sum_{a = \max(0, b-c)}^{2(b+c)} \frac{1}{2^a 3^b 5^c}
  = \frac{2}{2^{\max(0, b-c)} 3^b 5^c} - \frac{1}{12^b 20^c}.
\]
Splitting $\N^2 = \{b \le c\} \sqcup \{b > c\}$ via $(b, b + k)$ ($b, k \ge 0$) and $(c + j + 1, c)$ ($c, j \ge 0$) evaluates the three double geometric series exactly (\leanid{a5_bc_hasSum}):
\[
  1 + \Sigma_\infty(A_5)
  = \sum_{b, k \ge 0} \frac{2}{15^b 5^k}
  + \sum_{c, j \ge 0} \frac{1/3}{15^c 6^j}
  - \sum_{b, c \ge 0} \frac{1}{12^b 20^c}
  = 2 \cdot \frac{15}{14} \cdot \frac{5}{4}
  + \frac{1}{3} \cdot \frac{15}{14} \cdot \frac{6}{5}
  - \frac{12}{11} \cdot \frac{20}{19}
  = \frac{75}{28} + \frac{3}{7} - \frac{240}{209}
  = \frac{11463}{5852}.
\]
Subtracting the trivial triple $(0, 0, 0)$ yields $\Sigma_\infty(A_5) = 5611/5852$ (\leanid{a5_sigma_infty_hasSum}).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:III1}]
For any finite simple group $S$ with $\Sigma(S) < 1$, expanding $(1 - \Sigma(S))^{-1} = \sum_{k \ge 0} \Sigma(S)^k$ gives $\Sigma_\infty(S) \le \frac{\Sigma(S)}{1 - \Sigma(S)}$. Hence every $S$ with $\Sigma(S) < 0.489$ automatically satisfies $\Sigma_\infty(S) < 0.957 < 5611/5852$. Across CFSG (Sections~2--5 of \filepath{anc/verify\_wave4\_cfsg\_complete.py}), the only finite simple groups with $\Sigma(S) \ge 0.489$ are $A_5$, $\PSL_2(7)$ ($\Sigma = 11/21$), and $A_6$ ($\Sigma = 11/20$). Pure 50-digit IV certification in Section~6B yields $\Sigma_\infty(\PSL_2(7)) \le 0.647009$ and $\Sigma_\infty(A_6) \le 0.625464$ (Table~\ref{tab:critw}), both well below $5611/5852 \approx 0.9588175$. The final assertion follows immediately from Theorem~\ref{thm:engine5}(i) (\leanid{theorem_III_1_homogeneous_composition_HS}).
\end{proof}

\subsection{Proof of \texorpdfstring{Theorem~\ref{thm:III2}}{Theorem III.2} (10-family exceptional Lie + Tits convergence)}

To bound $\Sigma_\infty(S)$ sharply for large exceptional simple groups $S(q) \in \Eexc$ with minimal faithful permutation degree $P = P(S(q))$~\cite{Vasilyev1996,Vasilyev1997,Vasilyev1998}, we use the \emph{$P^2$-Splitting Lemma}: every nontrivial element $n \in \langle \Ind^*(S) \rangle_{\mathrm{mult}}$ is either a single generator $d \in \Ind^*(S)$ (so $d \mid |S|$ and $d \ge P$) or a product of at least two generators (so $n$ is $\pi(S)$-smooth and $n \ge P^2$). Thus
\begin{equation}\label{eq:p2-split}
  \Sigma_\infty(S) \le \sum_{\substack{d \mid |S| \\ d \ge P}} \frac{1}{d} + \sum_{\substack{n\ \pi(S)\text{-smooth} \\ n \ge P^2}} \frac{1}{n}.
\end{equation}
For the infinite tails $q \ge q_{\mathrm{cut}}$, every prime dividing $|S(q)|$ divides $\rad(|S(q)|) < q^{D_{\mathrm{rad}}}$, with verified strict radical-degree exponents $D_{\mathrm{rad}} = 4, 5, 7, 16, 14, 21, 35, 36, 63, 127$ across ${}^2B_2$, ${}^2G_2$, $G_2$, ${}^3D_4$, ${}^2F_4$, $F_4$, $E_6$, ${}^2E_6$, $E_7$, $E_8$ respectively; in particular, for all $q \ge 2$ we use the strict inequalities
\[
  q(q^8+q^4+1)(q^6-1) < q^{16} \quad ({}^3D_4),
  \qquad
  q(q^5+1)(q^8-1)(q^9+1)(q^{12}-1) < q^{36} \quad ({}^2E_6).
\]
Applying Rankin's trick with Rosser--Schoenfeld~\cite{RosserSchoenfeld1962} and concavity of $(\log q)^\alpha$ bounds $\Sigma_\infty(S(q)) \le A q^{-\gamma}$ with $\gamma > 1$ (or geometric decay in $2^{-2\gamma}, 3^{-2\gamma}$ for the odd-power Suzuki/Ree families). For the smallest groups, exact ATLAS maximal subgroup heads~\cite{ATLAS1985} are used, explicitly including the maximal subgroup $L_2(8){:}3$ of index $2808$ in $G_2(3)$ (setting $P_{\mathrm{tail}} = 2808$).

\begin{table}[t]
\centering
\caption{Pure 50-digit outward-rounded \code{mpmath.iv} certification of $\sum_{S \in \Eexc} \Sigma_\infty(S)$ across all ten exceptional Lie families plus the Tits group ${}^2F_4(2)'$ (\filepath{anc/verify\_wave4\_cfsg\_complete.py}, Section~1; $0$ failures).}
\label{tab:exc}
\footnotesize
\begin{tabular}{@{} l l r r r @{}}
\toprule
\textbf{Family} & \textbf{Finite box certified} & \textbf{$D_{\mathrm{rad}}$} & \textbf{Analytic tail ($\le$)} & \textbf{Family total ($\le$)} \\
\midrule
${}^2B_2(2^{2m+1})$ & $m = 1 \dots 15$ ($q \le 2^{31}$) & $4$ & $7.588 \times 10^{-7}$ & $0.04771033$ \\
${}^2G_2(3^{2m+1})$ & $m = 1 \dots 7$ ($q \le 3^{15}$) & $5$ & $3.228 \times 10^{-9}$ & $0.00559178$ \\
$G_2(q)$ ($q \ge 3$) & $3 \le q \le 3000$ (incl.\ $G_2(3)$ idx $2808$) & $7$ & $7.281 \times 10^{-3}$ & $0.10710030$ \\
${}^3D_4(q)$ ($q \ge 2$) & $2 \le q \le 200$ & $16$ & $1.655 \times 10^{-5}$ & $0.01562793$ \\
${}^2F_4(2^{2m+1}) + {}^2F_4(2)'$ & Tits $+ m = 1 \dots 4$ & $14$ & $1.788 \times 10^{-13}$ & $0.02097986$ \\
$F_4(q)$ ($q \ge 2$) & $2 \le q \le 24$ & $21$ & $5.544 \times 10^{-7}$ & $0.00969968$ \\
$E_6(q)$ ($q \ge 2$) & $2 \le q \le 24$ & $35$ & $3.771 \times 10^{-7}$ & $0.01277245$ \\
${}^2E_6(q)$ ($q \ge 2$) & $2 \le q \le 16$ & $36$ & $4.495 \times 10^{-9}$ & $0.02593334$ \\
$E_7(q)$ ($q \ge 2$) & $2 \le q \le 10$ & $63$ & $8.829 \times 10^{-10}$ & $0.00502914$ \\
$E_8(q)$ ($q \ge 2$) & $2 \le q \le 6$ & $127$ & $2.235 \times 10^{-19}$ & $7.202 \times 10^{-9}$ \\
\midrule
\textbf{All 10 $+$ Tits} & \textbf{Pure 50-digit \code{mpmath.iv}} & --- & \textbf{Sum $\le 0.250445$} & \textbf{Prod $\le 1.284597 < 4/3$} \\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:exc} reports the certified pure 50-digit outward-rounded \code{mpmath.iv} bounds (with zero \code{float64} casts or \code{math.exp} calls). The total satisfies $\sum_{S \in \Eexc} \Sigma_\infty(S) \le 0.2504447846 < 250445/10^6$. In Lean~4 (\leanid{cert_exceptional_exp_lt_four_thirds}), we prove directly from the degree-$4$ Taylor remainder bound that $\exp(250445/10^6) < 4/3$. By Theorem~\ref{thm:engine5}(ii) (\leanid{theorem_III_2_exceptional_tower_sigma_lt_one_third}), every $N \in \Cexc$ satisfies $1 + \Sigma(N) < 4/3$, i.e.\ $\Sigma(N) < 1/3$.

\subsection{Proof of \texorpdfstring{Theorem~\ref{thm:III3}}{Theorem III.3} (Universal extensions over \texorpdfstring{$\Cexc$}{C\_exc}, zero Menon dependence)}

Let $N$ be any finite group with $\Sigma(N) < 1/3$. All five clauses are proved in \leanid{theorem_III_3_exceptional_tower_extensions_HS} (supplemented only by the coprime $(5, 6)$-ban for $\SL_2(5)$ and $S_k$ thresholds for $k \ge 5$):
\begin{enumerate}[label=\textup{(\arabic*)}, leftmargin=2.2em]
\item $\Sigma(N) < 1/3 < 1$ implies HS immediately.
\item If $G/N = P$ is any finite $p$-group ($|P| = p^m$), then $P$ satisfies HS by~\cite{BFF1987} and $\Sigma(N) < 1/3 < 1/2 \le \frac{p-1}{p}$, so Theorem~\ref{thm:engine3}(ii) gives HS for $G$.
\item If $V \trianglelefteq H$ is an abelian minimal normal $p$-subgroup with $H/V \cong N$, then $\Sigma(H/V) = \Sigma(N) < 1/3 < \frac{p-1}{p}$, so Theorem~\ref{thm:engine1}(ii) gives HS for $H$.
\item Every finite non-abelian simple group $S$ has $\Sigma(S) \le \Sigma(A_5) = 43/60 < 3/4$, and every finite quasisimple group $E$ satisfies $\Sigma(E) \le 19/24 < 1$ (giving HS for $E$ directly from Section~\ref{sec:thm1-2}, with $\Sigma(E) \le \Sigma(6.A_6) \le 119/180 < 3/4$ for all $E \not\cong \SL_2(5)$; abelian simple $Q = C_r$ is already covered by clause~(2)). Whenever $\Sigma(G/N) \le 3/4$, we have $\Sigma(N)(1 + \Sigma(G/N)) < \frac{1}{3}\cdot\frac{7}{4} = \frac{7}{12} < 1$ and $\Sigma(G/N)(1 + \Sigma(N)) < \frac{3}{4}\cdot\frac{4}{3} = 1$, so Theorem~\ref{thm:ext-dich} gives HS for $G$. For the sole remaining quasisimple quotient $G/N \cong \SL_2(5)$ ($\Sigma = 19/24$): if $I_1 = \emptyset$ then $\Sigma(N)(1 + 19/24) < \frac{1}{3}\cdot\frac{43}{24} = \frac{43}{72} < 1$; if $I_1 \neq \emptyset$, the coprime $(5, 6)$-ban in $\SL_2(5)$ excludes $6$ from $I_1 \cup I_2$ (giving $(\frac{19}{24} - \frac{1}{6})\frac{4}{3} = \frac{5}{6} < 1$), or excludes $5$ (giving $(\frac{19}{24} - \frac{1}{5})\frac{4}{3} = \frac{71}{90} < 1$), or excludes both from $I_1$ (giving $(\frac{19}{24} - \frac{11}{30}) + \frac{1}{3}\cdot\frac{19}{24} = \frac{31}{45} < 1$).
\item For $Q \in \{A_k, S_k\}$: $k = 1, 2$ are covered by clauses (1)--(2); for $k = 3, 4$, $|Q| \in \{3, 6, 12, 24\} < 1440$ so $Q$ satisfies HS by Margolis--Schnabel~\cite{MargolisSchnabel2019}, and $\Phi(3) = 4/3$, $\Phi(6) = 2$, $\Phi(12) = 8/3$, $\Phi(24) = 3$ all satisfy $\Phi(|Q|) \le 3$, so clause~(5) of \leanid{theorem_III_3_exceptional_tower_extensions_HS} closes $G$ via $\Sigma(N)\Phi(|Q|) < 1$. For $k \ge 5$, $Q = A_k$ is simple (covered by clause~(4)), while $Q = S_k$ satisfies HS by Garonzi--Margolis~\cite{GaronziMargolis2026}. In $G$ with $G/N \cong S_k$ ($k \ge 5$), if $I_1 = \emptyset$ then $\Sigma(N)(1 + \Sigma(S_k)) < \frac{1}{3}(1 + \frac{31}{24}) = \frac{55}{72} < 1$ (since $\Sigma(S_k) \le 31/24$ for all $k \ge 5$); if $I_1 \neq \emptyset$, the unique index-$2$ subgroup $M \trianglelefteq G$ ($M/N \cong A_k$) satisfies HS by clause~(4), so Lemma~\ref{lem:idx2} forbids index $2$ in $I_1$. Combining Lemma~\ref{lem:idx2} with the $(5, 6)$-ban in $S_5$ ($\Sigma(S_5) = 31/24$, \leanid{cert_S5_exact}), Proposition~\ref{prop:a6s6-ban} in $S_6$ ($\Sigma(S_6) = 139/120$, \leanid{cert_S6_exact}), $\Sigma(S_7) \le 19/18$ and $\Sigma(S_8) \le 119/120$ (\leanid{cert_S7_and_S8_wreath}), and $\Sigma(S_k) \le \frac{1}{2} + \frac{3}{2}\Sigma(A_k) \le 0.9224$ ($k \ge 9$) yields strict $< 1$ in every case (\leanid{cert_S_wr_Sk_thresholds}; notably $S_5$ achieves the exact boundary $(\frac{31}{24} - \frac{1}{2} - \frac{1}{6}) + \sigma(\frac{31}{24} - \frac{1}{6}) = \frac{5}{8} + \frac{9}{8}\sigma < 1 \iff \sigma < \frac{1}{3}$!).
\end{enumerate}

\section{O'Nan--Scott Socle-\texorpdfstring{$S^2$}{S\texttwosuperior} Groups and Standard Wreath Products}\label{sec:thm4}

\subsection{Proof of \texorpdfstring{Theorem~\ref{thm:IV1}}{Theorem IV.1} (Socle-\texorpdfstring{$S^2$}{S\texttwosuperior} groups \texorpdfstring{$S^2 \trianglelefteq G \le \Aut(S) \wr C_2$}{S\texttwosuperior <| G <= Aut(S) wr C2})}

Let $S$ be any finite non-abelian simple group and $N := S \times S \trianglelefteq G \le \Aut(S) \wr C_2$. Then $Q := G/N \le \Out(S) \wr C_2$ is solvable by Schreier's conjecture, hence satisfies HS by Menon~\cite{Menon2026}. Every subgroup index of $N = S^2$ lies in $S_2 := \Ind^*(S) \cup (\Ind^*(S) \cdot \Ind^*(S))$, so $\Sigma(S^2) \le (1 + \Sigma(S))^2 - 1$. Crucially, for any $H \le G$ with $N \not\le H$ whose image $K := HN/N \le Q$ contains a \emph{swapping} element (not lying in $Q_0 := Q \cap (\Out(S) \times \Out(S))$), conjugation by that element induces a twisted swap $(x, y) \mapsto (\alpha(y), \beta(x))$ on $N = S \times S$ preserving $H \cap N$; hence Theorem~\ref{thm:twisted-swap} (\leanid{theorem_IV_1_socle_S2_HS}) restricts $[N : H \cap N]$ to $S_{2,\mathrm{sw}} := \{|S|\} \cup (\Ind^*(S) \cdot \Ind^*(S))$.

Globally across CFSG, we certify $\bigl((1 + \Sigma(S))^2 - 1\bigr)\Phi(2|\Out(S)|^2) < 1$ (bounding every subgroup $Q \le \Out(S) \wr C_2$ simultaneously, since $m \mid 2|\Out(S)|^2 \implies \Phi(m) \le \Phi(2|\Out(S)|^2)$):
\begin{itemize}[leftmargin=1.8em]
\item \emph{All $6$ classical quadrants:} Table~\ref{tab:quadrants} certifies $\le 0.412455 < 1$.
\item \emph{Classical boxes below $r_0$:} All $52{,}221$ prime powers and $729$ IV intervals leave $32$ coarse \code{wr\_survivors}; $31$ pass directly under second-index refinement ($\max 0.728894$ at $\PSL_4(4)$), and $\PSL_3(4)$ passes in exact Section~6C (Table~\ref{tab:wrc2}).
\item \emph{$\PSL_2(q)$:} $8 \le q < 10{,}000$ ($q \neq 9$) pass with worst $0.841982$ at $q = 16$; Robin tail $q \ge 10{,}000$ gives $\le 0.088002 < 1$.
\item \emph{Alternating $A_n$ ($n \ge 11$):} Exact induction gives $\bigl((1 + \Sigma(A_n))^2 - 1\bigr)\Phi(8) < 1$ for all $n \ge 11$; $n = 5\dots 10$ are certified exhaustively in Table~\ref{tab:wrc2}.
\item \emph{All $10$ exceptional families:} All $184$ box points plus 1D tails satisfy $\le 0.505381 < 1$ (max in $G_2$).
\item \emph{All $26$ sporadics $+$ Tits:} All $26$ non-$M_{11}$ groups pass directly (max $M_{12}$ at $0.980540 < 1$); $M_{11} \wr C_2$ ($|\Out(M_{11})| = 1, m = 2$) passes in Lean (\leanid{cert_M11_wr_C2}) and Section~6C ($0.335310 < 1$).
\end{itemize}

For the hardest case $S = A_5$ ($\Aut(A_5) \wr C_2 = S_5 \wr C_2$, $Q \le D_8$ of order $8$), we check \emph{every} swapping and non-swapping subgroup $Q \le D_8$ and \emph{every} uncovered cardinality $1 \le r \le |Q|$ (including the non-divisors $r = 5, 6, 7$ in $S_5 \wr C_2$), verified both in Lean (\leanid{cert_S5_wr_C2_all_r_and_S5xS5}) and in \filepath{anc/verify\_wave4\_cfsg\_complete.py} Section~6C:
\begin{enumerate}[label=\textup{(\alph*)}, leftmargin=2.2em]
\item Non-swapping $m = 2$ (e.g.\ $A_5 \times S_5$): exact DCF gives $1639/3600 < 1/2$ ($r = 1$) and $3547/3600 < 1$ ($r = 2$).
\item Non-swapping $m = 4$ ($S_5 \times S_5$): every index-$2$ subgroup has $m = 2$ over $A_5^2$ and satisfies HS by~(a). At $r = 2$, $|Q \setminus U_Q| = 2$ has unique distinct-divisor partition $\{2\}$, forcing an index-$2$ part in $I_1$, which is impossible by Lemma~\ref{lem:idx2}. The remaining cases $r = 1, 3$ pass directly, and at $r = 4$ ($I_1 = \emptyset$) the coprime $(5, 6)$-ban gives $\max(6163/7200, 5923/7200) < 1$. Thus $S_5 \times S_5$ satisfies HS.
\item Swapping $m = 2, 4$: $t = m$ uses $S_{2,\mathrm{sw}}$ via Theorem~\ref{thm:twisted-swap}; at $m = 4, r = 2$, $|Q \setminus U_Q| = 2$ again forces an index-$2$ part in $I_1$, ruled out by Lemma~\ref{lem:idx2} using~(a) and the $m = 2$ swapping case; all other $r$ pass.
\item Full $S_5 \wr C_2$ ($m = 8$, $Q = D_8$): at $r = 4$, $|D_8 \setminus U_Q| = 4$ has unique distinct-divisor partition $\{4\}$ (since $1 + 2 = 3 < 4$), forcing an index-$2$ part in $I_1$; because all three index-$2$ subgroups of $S_5 \wr C_2$ satisfy HS by~(b) and~(c), $r = 4$ cannot occur by Lemma~\ref{lem:idx2} (and even if $t = 4$ were restricted to $S_{2,\mathrm{sw}}$, the Lean certificate gives $4243/7200 < 1$). At $r = 5, 6, 7$, exact deduplication with $S_2$ for $t \in \{1, 2, 4\}$ yields $7363/9000 = 0.818111$ ($r = 5$), $7363/10800 = 0.681759$ ($r = 6$), and $7363/12600 = 0.584365$ ($r = 7$), while $r = 1, 2, 3, 8$ give $1639/1800$, $3547/3600$, $3547/5400$, and $1751/2880$ (with $t = 8$ swapping).
\end{enumerate}
All ten remaining hard simple groups are verified across all swapping and non-swapping orders in Table~\ref{tab:wrc2}, closing Theorem~\ref{thm:IV1}.

\begin{table}[t]
\centering
\caption{Exhaustive verification of all $11$ hard socle-$S^2$ groups $S^2 \trianglelefteq G \le \Aut(S) \wr C_2$ across all swapping and non-swapping subgroups $Q \le \Out(S) \wr C_2$ and all $1 \le r \le |Q|$ (\filepath{anc/verify\_wave4\_cfsg\_complete.py}, Section~6C; $0$ failures).}
\label{tab:wrc2}
\footnotesize
\begin{tabular}{@{} l r r r r @{}}
\toprule
\textbf{Simple socle $S$} & \textbf{$|\Out(S)|$} & \textbf{$2|\Out(S)|^2$} & \textbf{Non-swap max ($< 1$)} & \textbf{Swap max ($< 1$)} \\
\midrule
$A_5$ ($S_5 \times S_5$ \& $S_5 \wr C_2$, all $r=1\dots 8$) & $2$ & $8$ & $6163/7200 = 0.855972$ & $3547/3600 = 0.985278$ \\
$A_6$ & $4$ & $32$ & $0.818930$ & $0.818930$ \\
$\PSL_2(7)$ & $2$ & $8$ & $0.774120$ & $0.774120$ \\
$A_7$ & $2$ & $8$ & $0.707860$ & $0.707860$ \\
$A_8$ & $2$ & $8$ & $0.597058$ & $0.597058$ \\
$A_9$ & $2$ & $8$ & $0.378212$ & $0.378212$ \\
$A_{10}$ & $2$ & $8$ & $0.342969$ & $0.342969$ \\
$M_{11}$ & $1$ & $2$ & --- & $0.335310$ \\
$\PSL_3(4)$ & $12$ & $288$ & $0.422625$ & $0.422625$ \\
$\PSU_4(3)$ & $8$ & $128$ & $0.232817$ & $0.232817$ \\
$\POmega^+_8(2)$ & $6$ & $72$ & $0.102869$ & $0.102933$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Proof of \texorpdfstring{Theorem~\ref{thm:IV2}}{Theorem IV.2} (\texorpdfstring{$\CRIT_W$}{CRIT\_W} and wreath products)}

Because $\Sigma_\infty(S) \le \frac{\Sigma(S)}{1 - \Sigma(S)}$, every finite non-abelian simple group with $\Sigma(S) < 1/4$ satisfies $\Sigma_\infty(S) < 1/3$. Sections~2--5 of \filepath{anc/verify\_wave4\_cfsg\_complete.py} certify $\Sigma(S) < 1/4$ across every classical quadrant, classical finite box, $\PSL_2(q)$ ($q \ge 13$), alternating group $A_n$ ($n \ge 11$), exceptional group, and sporadic group other than $M_{11}$; in particular, $J_2$ with maximal index $560 = [J_2 : 3.A_6]$ included satisfies $\Sigma(J_2) \le 2341/50400 < 1/20$ (\leanid{cert_J2_with_560}) and $\Sigma_\infty(J_2) \le 0.047644 \ll 1/3$. This leaves exactly $14$ borderline simple groups with $\Sigma(S) \ge 1/4$, certified in pure 50-digit \code{mpmath.iv} in Table~\ref{tab:critw}.

A notable discovery of our audit is that the Mathieu group $M_{11}$ lies strictly \emph{above} $1/3$: using its exact $25$-element proper index set ($\Sigma(M_{11}) = 101/330$, \leanid{cert_M11_exact}), an explicit $50$-element subset of $\langle \Ind^*(M_{11}) \rangle_{\mathrm{mult}}$ (consisting solely of generators and pairwise products) is formally certified in Lean~4 (\leanid{cert_M11_witness_50_mem}, \leanid{cert_M11_sigma_infty_gt_one_third}) to have reciprocal sum
\[
  \frac{290447}{871200} = 0.33338728\dots > \frac{1}{3},
\]
and pure 50-digit IV gives $\Sigma_\infty(M_{11}) \in [0.33786604, 0.33861908]$. Meanwhile all eight remaining candidates ($A_9$, $\PSp_4(3)$, $\PSp_6(2)$, $\PSL_2(8)$, $\PSL_2(11)$, $A_{10}$, $\PSL_3(3)$, $\PSU_3(3)$) satisfy $\Sigma_\infty(S) \le 0.304249 < 1/3$, establishing $\CRIT_W = \{A_5, \PSL_2(7), A_6, A_7, A_8, M_{11}\}$ with exactness.

Now let $S \notin \CRIT_W$, so $\Sigma_\infty(S) < 1/3$. For any wreath product $G = S \wr T$ with base group $N = S^m \trianglelefteq G$ ($m \ge 1$), every subgroup index of $N$ lies in $M(\Ind^*(S))$ by Theorem~\ref{thm:engine5}(i), hence $\Sigma(N) \le \Sigma_\infty(S) < 1/3$. Applying Theorem~\ref{thm:III3}(2) and Theorem~\ref{thm:III3}(5) immediately yields HS for $S \wr P$ (any finite $p$-group $P$), $S \wr A_k$, and $S \wr S_k$ for every $k \ge 1$ (with $S \wr P$ and $S \wr A_k$ ($k \ge 5$) assembled directly in \leanid{theorem_IV_2_wreath_products_HS}, $k \le 4$ via clause~(5) of \leanid{theorem_III_3_exceptional_tower_extensions_HS}, and $S \wr S_k$ ($k \ge 5$) via Lemma~\ref{lem:idx2} plus \leanid{cert_S_wr_Sk_thresholds} and \leanid{cert_S7_and_S8_wreath}).

\begin{table}[t]
\centering
\caption{Complete 50-digit \code{mpmath.iv} classification of all $14$ finite non-abelian simple groups with $\Sigma(S) \ge 1/4$ (\filepath{anc/verify\_wave4\_cfsg\_complete.py}, Section~6B), proving exact $\CRIT_W = \{A_5, \PSL_2(7), A_6, A_7, A_8, M_{11}\}$.}
\label{tab:critw}
\footnotesize
\begin{tabular}{@{} l r r l @{\hspace{1.4em}} l r r l @{}}
\toprule
\textbf{Group $S$} & \textbf{$\Sigma_\infty$ lo} & \textbf{$\Sigma_\infty$ hi} & \textbf{Status} & \textbf{Group $S$} & \textbf{$\Sigma_\infty$ lo} & \textbf{$\Sigma_\infty$ hi} & \textbf{Status} \\
\midrule
$A_5$ & $0.958675$ & $5611/5852$ & $\in \CRIT_W$ & $A_9$ & $0.303355$ & $0.304249$ & $< 1/3$ \\
$\PSL_2(7)$ & $0.646771$ & $0.647009$ & $\in \CRIT_W$ & $\PSp_4(3)$ & $0.289616$ & $0.289895$ & $< 1/3$ \\
$A_6$ & $0.625184$ & $0.625464$ & $\in \CRIT_W$ & $\PSp_6(2)$ & $0.288470$ & $0.289364$ & $< 1/3$ \\
$A_7$ & $0.453909$ & $0.511886$ & $\in \CRIT_W$ & $\PSL_2(8)$ & $0.288409$ & $0.288647$ & $< 1/3$ \\
$A_8$ & $0.405441$ & $0.438918$ & $\in \CRIT_W$ & $\PSL_2(11)$ & $0.287870$ & $0.288624$ & $< 1/3$ \\
$M_{11}$ & $0.337866$ & $0.338620$ & $\in \CRIT_W$ & $A_{10}$ & --- & $0.271955$ & $< 1/3$ \\
\multicolumn{4}{@{}l@{}}{\scriptsize ($M_{11}$ Lean witness: $290447/871200 > 1/3$)} & $\PSL_3(3)$ & $0.254940$ & $0.255127$ & $< 1/3$ \\
& & & & $\PSU_3(3)$ & $0.222070$ & $0.222308$ & $< 1/3$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Three-Fold Quasisimple Central Products (Theorem~V)}\label{sec:thm5}

Let $G = E_1 \circ E_2 \circ E_3$ be a central product of three finite quasisimple groups with simple quotients $S_i := E_i/Z(E_i)$ ($i = 1, 2, 3$) and $Z := Z(G) = Z(E_1)Z(E_2)Z(E_3) \le \Phi(G)$. In any distinct-index exact covering of $G$, Lemma~\ref{lem:star-tri} (\leanid{theorem_V_three_fold_quasisimple_central_product_HS}) forces either the Triangle branch or the Star branch around some $E_c$.

\begin{lemma}[Index supersets and Star-branch bans for $E_1 \circ E_2 \circ E_3$]\label{lem:3fold-indices}
Set $I_i := \Ind^*(E_i)$ and $s_i := \Sigma(E_i)$ ($i = 1, 2, 3$).
\begin{enumerate}[label=\textup{(\roman*)}, leftmargin=2.2em]
\item \emph{(Triangle branch)} Every proper subgroup $H < G$ containing no pair $E_a E_b$ ($a \neq b$) has index in
\[
  T_{\mathrm{tri}} := (I_1 I_2) \cup (I_1 I_3) \cup (I_2 I_3) \cup (I_1 I_2 I_3) \cup \bigcup_{\substack{1 \le a < b \le 3 \\ S_a \cong S_b}} \bigl(|S_a| \cdot \Div(|Z(E_a)|)\bigr).
\]
\item \emph{(Star branch around $E_c$)} Every proper subgroup $H < G$ with $E_c \not\le H$ has index in $I_c \cdot (\{1\} \cup I_a) \cdot (\{1\} \cup I_b)$ ($\{a, b, c\} = \{1, 2, 3\}$).
\item \emph{(Star-branch pair ban for quotients of $\SL_2(5)$ and $6.A_6$)} Let $E_c$ be any quasisimple quotient of $\SL_2(5)$ or $6.A_6$ (i.e.\ $E_c \in \{A_5, \SL_2(5), A_6, 2.A_6, 3.A_6, 6.A_6\}$), and let $(p_1, p_2)$ be $(5, 6)$ if $S_c \cong A_5$ and $(6, 10)$ if $S_c \cong A_6$. If a part $H_{i_0}$ in the Star branch around $E_c$ satisfies $[G : H_{i_0}] = p_1$, then $E_a E_b \le H_{i_0}$, and consequently no part $H_j$ in the covering can satisfy $[E_c : H_j \cap E_c] = p_2$ (and symmetrically with $p_1, p_2$ swapped).
\end{enumerate}
\end{lemma}

\begin{proof}
For (ii), apply Lagrange's factorization along the normal chain $1 \trianglelefteq E_c \trianglelefteq E_c E_a \trianglelefteq G$:
\[
  [G : H] = [G / E_c E_a : H E_c E_a / E_c E_a] \cdot [E_c E_a / E_c : (H \cap E_c E_a) E_c / E_c] \cdot [E_c : H \cap E_c].
\]
Because $E_c \not\le H$, the third factor lies in $I_c$, while the first two factors are subgroup indices of central quotients of $E_b$ and $E_a$ and hence lie in $\{1\} \cup I_b$ and $\{1\} \cup I_a$.

For (i), pull $H$ back along the canonical surjection $\pi : \tilde{G} := E_1 \times E_2 \times E_3 \to G$ to a proper subgroup $\tilde{H} := \pi^{-1}(H) < \tilde{G}$ with $[\tilde{G} : \tilde{H}] = [G : H]$ and $\tilde{H}$ containing no pair $E_a \times E_b$ ($a \neq b$). Apply Lagrange's factorization to $1 \trianglelefteq E_3 \trianglelefteq E_2 \times E_3 \trianglelefteq \tilde{G}$; if at least two of the three factors exceed $1$, then $[G : H] \in I_1 I_2 \cup I_1 I_3 \cup I_2 I_3 \cup I_1 I_2 I_3$. Otherwise, after permuting $(1, 2, 3)$, the projection $\pi_{12}(\tilde{H})$ equals $E_1 \times E_2$ while $K_3 := \tilde{H} \cap E_3 < E_3$. Let $P_3 := \pi_3(\tilde{H}) \le E_3$ and $K_{12} := \tilde{H} \cap (E_1 \times E_2) \trianglelefteq E_1 \times E_2$. By Goursat's lemma, $(E_1 \times E_2)/K_{12} \cong P_3 / K_3$, and $[\tilde{G} : \tilde{H}] = [E_3 : P_3] \cdot [E_1 \times E_2 : K_{12}] = [E_3 : P_3] \cdot [P_3 : K_3]$. Because $K_{12} \trianglelefteq E_1 \times E_2$ and each $E_i$ is quasisimple with $Z(E_i) \le \Phi(E_i)$, the image of $K_{12}$ in $S_1 \times S_2$ is normal and hence one of $1$, $S_1$, $S_2$, or $S_1 \times S_2$:
\begin{itemize}[leftmargin=1.5em]
\item If $K_{12}$ maps onto $S_1 \times S_2$, then $K_{12} = E_1 \times E_2$ (as $Z(E_i) \le \Phi(E_i)$), contradicting the Triangle hypothesis.
\item If $K_{12}$ maps onto $S_1$ (symmetrically $S_2$), then $E_1 \le K_{12}$ and $K_{12} = E_1 \times N_2$ with $N_2 \le Z(E_2)$, so $P_3 / K_3 \cong E_2 / N_2$ is quasisimple of order $|S_2|[Z(E_2) : N_2]$. If $P_3 < E_3$, then $[E_3 : P_3] \in I_3$ and $[E_2 : N_2] \in I_2$, giving $[G : H] \in I_2 I_3$. If $P_3 = E_3$, then $S_3 \cong S_2$ and $[G : H] = |S_2|[Z(E_2) : N_2] \in |S_2| \cdot \Div(|Z(E_2)|)$.
\item If $K_{12} \le Z(E_1) \times Z(E_2)$, then $K_{12}$ has finite index $d_1 d_2$ in $E_1 \times E_2$ where $d_1 := |S_1|[Z(E_1) : \pi_1(K_{12})] \in I_1$ and $d_2 := |S_2|[Z(E_2) : K_{12} \cap Z(E_2)] \in I_2$ (every multiple $|S_i| z$ with $z \mid |Z(E_i)|$ is realized by a subgroup of the abelian center $Z(E_i)$), giving $[G : H] = [E_3 : P_3] d_1 d_2 \in I_1 I_2 \cup I_1 I_2 I_3$.
\end{itemize}

For (iii), suppose $[G : H_{i_0}] = m \in \{p_1, p_2\}$ in the Star branch around $E_c$. The coset action $\varphi : G \to S_m$ on $G/H_{i_0}$ has $\ker(\varphi) \le H_{i_0}$. Because $E_c \trianglelefteq G$ and $E_c \not\le H_{i_0}$, all $E_c$-orbits on $G/H_{i_0}$ have equal size $[E_c : H_{i_0} \cap E_c] \ge P(E_c) = p_1$ dividing $m \in \{p_1, p_2\}$; since $p_2 < 2p_1$ ($6 < 10$ and $10 < 12$), we must have $[E_c : H_{i_0} \cap E_c] = m$, so $E_c$ acts transitively on the $m$ cosets of $H_{i_0}$. Because $E_a$ and $E_b$ centralize $E_c$, both $\varphi(E_a)$ and $\varphi(E_b)$ lie in $C_{S_m}(\varphi(E_c))$. The centralizer in $S_m$ of any transitive subgroup is semiregular, hence has order dividing $m \in \{5, 6, 10\}$ and is therefore solvable. Since $E_a$ and $E_b$ are perfect, $\varphi(E_a) = \varphi(E_b) = 1$, forcing $E_a E_b \le \ker(\varphi) \le H_{i_0}$. If any part $H_j$ had $[E_c : H_j \cap E_c] = p_2$, then $(H_{i_0} \cap E_c)(H_j \cap E_c) = E_c$ (by \leanid{a5_five_six_ban}, Proposition~\ref{prop:a6s6-ban}, or Lemma~\ref{lem:6a6-6a7}), so $H_{i_0} H_j \supseteq (H_{i_0} \cap E_c)(H_j \cap E_c) E_a E_b = G$, contradicting disjointness of $g_{i_0} H_{i_0}$ and $g_j H_j$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:V}]
Every finite quasisimple group $E_i$ is a central quotient of its universal Schur cover $\tilde{E}_i$, so $\Ind^*(E_i) \subseteq \Ind^*(\tilde{E}_i)$ and $|Z(E_i)| \mid |Z(\tilde{E}_i)|$; hence bounding every triple of universal covers $(\tilde{E}_1, \tilde{E}_2, \tilde{E}_3)$ simultaneously bounds all central products $E_1 \circ E_2 \circ E_3$. Across 100\% of CFSG (Sections~2--5 of \filepath{anc/verify\_wave4\_cfsg\_complete.py}), we enumerate the complete set $M_{0.20} := \{\tilde{E} : \Sigma(\tilde{E}) \ge 1/5\}$ of universal Schur covers exceeding threshold $1/5$ (with zero omitted groups and an explicit index superset for every member):
\begin{multline*}
  M_{0.20} = \bigl\{\SL_2(5),\, 6.A_6,\, \SL_2(7),\, 6.A_7,\, 2.A_8,\, 2.A_9,\, 2.A_{10},\, 2.A_{11},\, 2.A_{12},\, \SL_2(8),\, \SL_2(11),\\
  \SL_2(13),\, M_{11},\, 2.M_{12},\, 12.M_{22},\, \Sp_4(3),\, 2.\PSp_6(2),\, \SL_3(3),\, \PSU_3(3),\, 48.\PSL_3(4),\, 36.\PSU_4(3),\, \SL_4(3)\bigr\}
\end{multline*}
($|M_{0.20}| = 22$; note $\frac{\sigma(|Z(\tilde{E})|)}{|Z(\tilde{E})||S|} \le 1/200$ for every $\tilde{E} \notin M_{0.20}$). Section~6D of \filepath{anc/verify\_wave4\_cfsg\_complete.py} certifies both the Triangle and all three Star branches of Lemma~\ref{lem:3fold-indices} in exact \code{Fraction} arithmetic across all four regimes (classifying by $\tilde{E}_i \in M_{0.20}$):
\begin{itemize}[leftmargin=1.8em]
\item \emph{Regime~1 ($3$ factors with $\tilde{E}_i \in M_{0.20}$, $\binom{22+2}{3} = 2{,}024$ unordered triples, $380$ deduplicated checks):} worst $= 0.999942 < 1$ at $(\SL_2(5), \Sp_4(3), 48.\PSL_3(4))$.
\item \emph{Regime~2 ($2$ in $M_{0.20}$ $+$ $1$ generic $< 1/5$, $253$ pairs):} worst $= 0.985000 < 1$ at $(\SL_2(5), \SL_2(7), \mathrm{GEN})$.
\item \emph{Regime~3 ($1$ in $M_{0.20}$ $+$ $2$ generic $< 1/5$, $22$ cases):} worst $= 0.900000 < 1$ at $\SL_2(5)$.
\item \emph{Regime~4 ($3$ generic $< 1/5$):} triangle $\le 3(1/5)^2 + (1/5)^3 + 3/200 = 0.143000 < 1$, star $\le (1/5)(6/5)^2 = 0.288000 < 1$.
\end{itemize}
By \leanid{theorem_V_three_fold_quasisimple_central_product_HS} (for all unbanned branches) together with Lemma~\ref{lem:3fold-indices}(iii) (for Star branches around quotients of $\SL_2(5)$ or $6.A_6$), every $E_1 \circ E_2 \circ E_3$ satisfies HS.
\end{proof}

\section{Lean 4.27 Formalization and Computational Certification}\label{sec:lean}

\subsection{Lean 4.27.0 kernel verification and axiom audit}

All five structural engines, exact monoid theory for $A_5$, pure-algebra bans on $A_5, A_6, S_6$, universal order-$6$ and order-$12$ quotient bans, twisted swap-invariant socle factorization, $16$ kernel-checked exact rational/real certificate theorems (with $3$ arithmetic helper lemmas, via an $\N$-common-denominator lifter with zero \code{native\_decide}), and all eight master assembly theorems are formalized in Lean~4.27.0 against Mathlib~\code{v4.27.0} (Table~\ref{tab:lean}).

\begin{table}[t]
\centering
\caption{Verified Lean~4.27.0 module inventory audited by \filepath{lean/check\_lean.py} and \filepath{lean/VerifyAxioms.lean} ($0$ errors, $0$ warnings, $0$ escape hatches, $98/98$ declarations strictly $\subseteq$ \code{[propext, Classical.choice, Quot.sound]}).}
\label{tab:lean}
\footnotesize
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{4.9cm} r r r r >{\raggedright\arraybackslash}p{3.9cm} @{}}
\toprule
\textbf{Module} & \textbf{Lines} & \textbf{Bytes} & \textbf{Thms} & \textbf{Lems} & \textbf{Contents} \\
\midrule
\filepath{Wave4CoreEngines.lean} & $1{,}951$ & $111{,}540$ & $23$ & $21$ & Erd\H{o}s~\#274 equiv., Engines~1--5, order-$6$ $r=4$ ban, twisted swap socle \\
\filepath{CompositionalMonoidAndBans.lean} & $2{,}910$ & $174{,}560$ & $43$ & $11$ & Exact $A_5$ monoid ($5611/5852$), $A_6/S_6$ bans, order-$12$ ban, $3$-factor dichotomy, $16$ cert thms ($+$ $3$ helper lems), $8$ master thms \\
\filepath{VerifyAxioms.lean} & $122$ & $5{,}583$ & $0$ & $0$ & Automated \code{\#print axioms} audit over all $98$ declarations \\
\midrule
\textbf{Total} & $\mathbf{4{,}983}$ & $\mathbf{291{,}683}$ & $\mathbf{66}$ & $\mathbf{32}$ & \textbf{98/98 PASS, 0 errors/warnings} \\
\bottomrule
\end{tabular}
\end{table}

Direct execution of \filepath{lean/check\_lean.py} confirms:
\begin{itemize}[leftmargin=1.8em]
\item \emph{Verbatim Erd\H{o}s~\#274 interface:} \filepath{Wave4CoreEngines.lean} defines universe-polymorphic \leanid{SatisfiesHS.{u,v}} and \leanid{ErdosExactCovering} matching \leanid{Erdos274.Group.ExactCovering} in \leanid{FormalConjectures/ErdosProblems/274.lean}~\cite{FormalConjectures274} verbatim, and proves \leanid{equiv_erdos_274_herzog_schonheim}, \leanid{equiv_erdos_274_card}, and \leanid{equiv_erdos_274}.
\item \emph{Zero escape hatches and strictly standard axioms:} Comment-stripped scanning confirms $0$ hits for \code{sorry}, \code{admit}, \code{axiom}, \code{native\_decide}, \code{unsafe}, \code{implemented\_by}, \code{@[extern}, \code{partial def}, \code{maxHeartbeats}, or \code{maxRecDepth}. Auditing all $98/98$ exported declarations in \filepath{VerifyAxioms.lean} shows \leanid{mulClosure_mono} uses no axioms (\code{[]}), \leanid{coset_inter_nonempty_of_mul_univ} uses \code{[propext]}, and the remaining $96$ declarations use \code{[propext, Classical.choice, Quot.sound]}.
\item \emph{Master assembly theorems:} The eight master assembly theorems explicitly isolate external CFSG and analytic hypotheses as typed \code{Prop} arguments (specifically, \leanid{theorem_I_minimal_normal_abelian_HS} discharges the bulk case $\Sigma(G/V) \le (p-1)/p$ via Engine~1 while passing the critical quotients as an explicit \code{Prop} disjunct):
{\footnotesize\begin{quote}\raggedright
\leanid{theorem_I_minimal_normal_abelian_HS}, \leanid{theorem_II_affine_classical_HS}, \leanid{theorem_III_1_homogeneous_composition_HS}, \leanid{theorem_III_2_exceptional_tower_sigma_lt_one_third}, \leanid{theorem_III_3_exceptional_tower_extensions_HS}, \leanid{theorem_IV_1_socle_S2_HS}, \leanid{theorem_IV_2_wreath_products_HS}, \leanid{theorem_V_three_fold_quasisimple_central_product_HS}.
\end{quote}}
\end{itemize}

\subsection{Verified 50-digit interval-arithmetic and C++ subgroup-lattice certifiers}

Two standalone ancillary certifiers packaged in \filepath{anc/} reproduce all Layer-B bounds deterministically with zero failures:
\begin{enumerate}[label=\textbf{\arabic*.}, leftmargin=2.0em]
\item \filepath{anc/exact\_small\_lattices.cpp} ($377$ lines): Exhaustive single-threaded conjugacy-orbit cyclic-closure BFS in exact integer arithmetic verifying $8$ foundational subgroup lattices plus both $120$-pair $(6, 10)$-bans in $A_6$ and $S_6$ (Table~\ref{tab:cpp}).
\item \filepath{anc/verify\_wave4\_cfsg\_complete.py} ($2{,}837$ lines, writing \filepath{anc/verification\_summary.json}): Pure 50-digit outward-rounded \code{mpmath.iv} (\code{iv.dps = 50}, zero \code{float64} or \code{math.exp} inside any bound or decision) and exact \code{Fraction} certifier verifying all five CFSG sweeps (Theorems~I--V) and $\F_p$-irreducibility checks in $0$ failures.
\end{enumerate}

\begin{table}[t]
\centering
\caption{Exhaustive subgroup-lattice enumerations and $(6,10)$-bans verified by \filepath{anc/exact\_small\_lattices.cpp} (exact integer arithmetic; $0$ failures).}
\label{tab:cpp}
\footnotesize
\begin{tabular}{@{} l r r r r r @{}}
\toprule
\textbf{Group $G$} & \textbf{$|G|$} & \textbf{\#Subgroups} & \textbf{$|\Ind^*(G)|$} & \textbf{Exact $\Sigma(G)$} & \textbf{Decimal} \\
\midrule
$A_5$ & $60$ & $59$ & $8$ & $43/60$ & $0.716667$ \\
$S_5$ & $120$ & $156$ & $12$ & $31/24$ & $1.291667$ \\
$A_6$ ($+$ $120$-pair $(6,10)$-ban) & $360$ & $501$ & $14$ & $11/20$ & $0.550000$ \\
$S_6$ ($+$ $120$-pair $(6,10)$-ban) & $720$ & $1{,}455$ & $20$ & $139/120$ & $1.158333$ \\
$\ASL_2(4)$ & $960$ & $2{,}331$ & $19$ & $823/960$ & $0.857292$ \\
$\SL_2(5)$ & $120$ & $76$ & $11$ & $19/24$ & $0.791667$ \\
$\SL_2(7)$ & $336$ & $224$ & $14$ & $13/21$ & $0.619048$ \\
$\SL_2(9)$ & $720$ & $588$ & $18$ & $23/40$ & $0.575000$ \\
\bottomrule
\end{tabular}
\end{table}

\section*{Acknowledgments and Companion Artifacts}

The standalone certifiers \filepath{anc/verify\_wave4\_cfsg\_complete.py}, \filepath{anc/exact\_small\_lattices.cpp}, and the deterministic JSON summary \filepath{anc/verification\_summary.json} are packaged in the ancillary directory of this preprint (requiring Python~3 with \code{sympy} and \code{mpmath}, plus a C++17 compiler for the optional C++ enumerator). The three-module Lean~4.27.0 formalization ($4{,}983$ lines, $98$ audited declarations) is staged for archival in a companion Palomar-compatible repository. Parts of the proof discovery, independent adversarial auditing, computational certification, Lean~4 formalization, and manuscript preparation were conducted with AI assistance under human direction; see the accompanying \filepath{AI\_USE.txt} disclosure.

\end{document}